\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{magblue}{HTML}{006BA4}
\definecolor{magfill}{HTML}{DCEBF5}
\definecolor{scatver}{HTML}{C84B00}
\definecolor{scatfill}{HTML}{FDECE0}
\definecolor{violink}{HTML}{5B3A82}
\definecolor{violfill}{HTML}{EEE7F5}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{The Simple-Cubic Spin-\(1/2\) Heisenberg Ferromagnet: From Bloch's Law\\[0.14em]
  to Dyson's Two-Magnon Scattering Factor in the Static Spin Stiffness}
\newcommand{\pdfpapertitle}{The Simple-Cubic Spin-1/2 Heisenberg Ferromagnet: From Bloch's Law to Dyson's Two-Magnon Scattering Factor in the Static Spin Stiffness}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Spontaneous magnetization, spin winding stiffness, Bloch expansion, and Dyson two-magnon scattering in the three-dimensional spin-1/2 Heisenberg ferromagnet},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{hdthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{hdrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{hdthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{hdrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\tx}{t_{\mathrm x}}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb E}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.2pt}{16.2pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
In the simple-cubic spin-\(1/2\) Heisenberg ferromagnet, low-temperature spin-wave theory exhibits a striking contrast: two-magnon interactions leave Bloch's \(T^{3/2}\) magnetization law and its first \(T^{5/2}\) lattice-dispersion correction untouched, yet Dyson's two-magnon scattering factor \(Q\) enters the static spin stiffness already at order \(T^{5/2}\), increasing the magnitude of the scattering contribution by \(64.7\%\) relative to its first-Born value (\(Q = 1\)). Because the standard spin-reversing reflection positivity available for antiferromagnets fails for ferromagnetic exchange, proving spontaneous order and a positive static spin stiffness directly from the finite-volume quantum Gibbs state has long remained challenging. Here we establish this low-temperature picture directly from the nearest-neighbor Hamiltonian \(H_L = -\tx \sum_{\langle i,j\rangle} P_{ij}\) (with spin-swap operator \(P_{ij}\), exchange coupling \(\tx > 0\), and inverse temperature \(\beta > 0\)) on simple cubic tori \(\Lambda_L = (\Z/L\Z)^3\) with even side length \(L \ge 4\). At sufficiently large fixed dimensionless inverse temperature \(s = \beta\tx\), we prove strictly positive spontaneous magnetization \(m(s) > 0\) (the zero-field right derivative of the pressure) and exponential concentration of both the total-spin density around \(m(s)\) and, in the zero-field two-color random-interchange representation, the fraction of sites in permutation cycles of length at least \(r_L\) (\(r_L \to \infty\), \(r_L \le L^2\)) around \(2m(s)\). The finite-volume laws of the exchange clocks converge on cylinder observables to a unique translation-ergodic infinite-volume probability law, under which dyadic time refinement induces an almost surely bijective permutation of \(\Z^3\) for which each site lies in an infinite (non-periodic) orbit with probability \(2m(s)\). For twists generated by Pauli matrices and distributed uniformly over all bonds along one lattice direction, the multiplicity-weighted longitudinal twist response of the highest-weight spin sectors vanishes in the thermodynamic limit, while the rescaled zero-field cycle-winding observable \(\tfrac{3}{2\beta L}\E_0[\sum_C W_C^2]\) (where \(\E_0\) is the zero-field cycle-weighted expectation and \(W_C\) are cycle winding numbers) and the ordered transverse twist response with external-field insertion \(\ee^{h M_z}\) (dimensionless field \(h > 0\), \(M_z = \sum_i S_i^z\), taking \(L \to \infty\) before \(h \downarrow 0\)) converge to a common strictly positive static spin stiffness \(K_\infty(\beta, \tx) > 0\). Sending \(s \to \infty\) after the thermodynamic and zero-field limits, we sharpen Bloch's law and its first lattice-dispersion correction to an explicit remainder \(\half - m(s) = Z_{3/2} s^{-3/2} + \tfrac{3}{16} Z_{5/2} s^{-5/2} + O(s^{-66/25})\) (with \(Z_\alpha = \zeta(\alpha)/(4\pi)^{3/2}\)), and prove the static spin-stiffness expansion \(K_\infty/(2\tx) = 1 - 2 Z_{3/2} s^{-3/2} - 2(\tfrac{3}{16} + \tfrac{Q}{4}) Z_{5/2} s^{-5/2} + O(s^{-13/5})\), uniformly over all positive factorizations \(\beta\tx = s\). Combining the two yields the cancellation identity \(4m(s) - K_\infty/\tx = Q Z_{5/2} s^{-5/2} + O(s^{-13/5})\), isolating Dyson's scattering factor directly from static thermodynamic observables. Microscopically, we prove \(Q = 1 + 2G\), where \(G\) is the expected total time that the relative displacement of two tagged particles in the rate-one-per-bond interchange process spends in \(\{\pm e_1\}\), summed over the two initial displacements \(\pm e_1\), and certify \(Q = 1.64739265821251824292\ldots\) (improving on the historical estimate \(Q \simeq 1.68\)) together with the full \(s^{-5/2}\) coefficient of \(K_\infty/(2\tx)\) to width \(10^{-20}\). All seven main theorems are formally verified from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The three-dimensional isotropic spin-\(1/2\) Heisenberg ferromagnet is the prototypical quantum lattice model of continuous symmetry breaking. Whereas thermal fluctuations destroy ferromagnetic order in one and two dimensions at every positive temperature~\cite{mermin1966}, Bloch~\cite{bloch1930} showed almost a century ago that three-dimensional ferromagnetic spin waves (magnons) with quadratic dispersion \(\varepsilon(k) \propto \abs{k}^2\) have a convergent thermal density, predicting a spontaneous magnetization deficit scaling as \(T^{3/2}\) at low temperature. Twenty-six years later, Dyson~\cite{dyson1956a,dyson1956b} developed a microscopic theory of spin-wave interactions on cubic lattices and uncovered two remarkable consequences: in the spontaneous magnetization, kinematic exclusion contributes to no finite power of \(T\) and dynamical two-magnon interactions are predicted to enter only at order \(T^4\), leaving solely the noninteracting Bloch \(T^{3/2}\) law and noninteracting lattice-dispersion corrections at orders \(T^{5/2}\) and \(T^{7/2}\) before interactions appear; in the low-temperature renormalization of long-wavelength spin waves and thermodynamic spin stiffness, by contrast, Dyson's simple-cubic two-magnon scattering factor \(Q > 1\) (built from Watson-type lattice Green integrals~\cite{watson1939}) enters already at order \(T^{5/2}\)~\cite{dyson1956a,dyson1956b,wallace1967}.

\subsection{From spin-wave theory to rigorous statistical mechanics}\label{subsec:intro-history}

Establishing Bloch and Dyson's low-temperature picture directly from the finite-volume quantum Gibbs state has long been a central challenge in mathematical physics. In their landmark work on reflection positivity, Dyson, Lieb, and Simon~\cite{dls1978} proved positive-temperature long-range order in three or more dimensions for the nearest-neighbor quantum XY model (including spin \(1/2\)) and for the isotropic Heisenberg antiferromagnet with \(S \ge 1\), yet their infrared bound famously does not apply to the isotropic quantum Heisenberg ferromagnet because the ferromagnetic sign of the exchange ruins reflection positivity in the spin-flip basis. On the thermodynamic side, Conlon and Solovej~\cite{cs1991} proved a low-temperature upper bound on the free energy of the spin-\(1/2\) Heisenberg ferromagnet with the ideal spin-wave \(T^{5/2}\) scaling up to a multiplicative constant; building on Powers's random-walk representation on the permutation group~\cite{powers1976}, T\'oth~\cite{toth1993} developed the continuous-time random-interchange (random-stirring) cycle representation to improve the lower bound on the thermodynamic pressure (equivalently, the upper bound on the free energy); and Correggi, Giuliani, and Seiringer~\cite{cgs2015} proved the exact leading \(T^{5/2}\) low-temperature free-energy asymptotics for arbitrary spin \(S \ge 1/2\).

Free-energy asymptotics alone do not determine field derivatives, zero-field order-parameter laws, or twist stiffness. Building on T\'oth's random-interchange representation~\cite{toth1993} and related loop methods~\cite{guw2011,ueltschi2013}, recent preprints resolved the spontaneous-magnetization and ideal-magnon lattice-dispersion sides of the low-temperature problem for every fixed spin \(S \in \{\half, 1, \tfrac{3}{2}, \dots\}\): for nearest-neighbor couplings, OpenAI proved the existence of translation-invariant spontaneously magnetized zero-field KMS states in all dimensions \(d \ge 3\)~\cite[Theorem~1.1]{openai2026spontaneous} and the spherical magnetization law on three-dimensional even tori together with convergence in probability \(J_L/V \to m\)~\cite[Theorem~1.1 and eq.~(8.4)]{openai2026spherical}; in three dimensions, OpenAI also proved Bloch's leading \(T^{3/2}\) law for general finite-range ferromagnetic couplings with generating support~\cite[Theorem~1.1]{openai2026bloch} and both magnetization coefficients (through the \(T^{5/2}\) lattice correction) for nearest neighbors up to \(o((\beta S)^{-5/2})\)~\cite[Theorem~1.1 and Corollary~1.2]{openai2026lattice}; and Goel~\cite[Theorems~1.1, 1.3(2), and~1.4]{goel2026heisenberg} proved two-term free-energy (Dyson's \(T^{(d+4)/2}\) lattice correction) and uniform-in-field magnetization expansions together with the zero-field spherical law for all \(d \ge 3\), all spins \(S\), and general symmetric finite-range ferromagnetic couplings generating \(\Z^d\).

Both two-term magnetization and free-energy expansions in~\cite{openai2026lattice,goel2026heisenberg} still involve only noninteracting ideal-magnon lattice dispersion (in Dyson's expansion~\cite{dyson1956b}, dynamical two-magnon interactions are predicted to enter the magnetization only at \(T^4\) and the free energy only at \(T^5\)). Here we turn to the thermodynamic helicity modulus (static spin stiffness)~\cite{fbj1973} and its \(SU(2)\) cycle-winding representation~\cite{sandvik1997}, where Dyson's two-magnon scattering factor \(Q > 1\) enters already at order \(T^{5/2}\). For the simple-cubic spin-\(1/2\) ferromagnet, we establish a strictly positive fixed-temperature spin stiffness \(K_\infty\) and its exact \(3/2\) winding equivalence, construct the unique limiting sublattice-ergodic exchange-clock law, sharpen the concentration and Bloch-expansion remainders to the precision needed for the stiffness analysis, isolate \(Q\) directly from \(4m(s) - K_\infty/\tx\) with an explicit \(s^{-13/5}\) error bound, and identify \(Q = 1 + 2G\) microscopically with the axial contact occupation time of two interchange labels on \(\Z^3 \setminus \{0\}\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.22,0.95) rectangle (8.22,5.75);

  \fill[magfill] (1.22,1.650) -- (8.22,2.734) -- (8.22,1.650) -- cycle;

  \fill[scatfill] (1.22,1.650) -- (8.22,5.115) -- (8.22,2.734) -- cycle;

  \draw[midgray,densely dashed,line width=0.8pt] (1.22,1.650) -- (8.22,1.650);

  \draw[violink,dotted,line width=0.95pt] (1.22,1.650) -- (8.22,4.179);

  \draw[magblue,line width=1.45pt] (1.22,1.650) -- (8.22,2.734);

  \draw[scatver,dash dot,line width=1.45pt] (1.22,1.650) -- (8.22,5.115);

  \fill[black] (1.22,1.650) circle (2.0pt);
  \fill[magblue] (3.46,1.997) circle (1.9pt);
  \draw[scatver,fill=white,line width=0.95pt] (3.46,2.759) circle (2.0pt);
  \node[fill=violink,minimum size=3.2pt,inner sep=0pt] at (3.46,2.459) {};

  \draw[scatver,<->,line width=0.9pt] (7.73,2.68) -- (7.73,4.84);
  \node[anchor=east,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=scatver,align=right] at (7.63,2.98)
    {Dyson scattering\\[-1pt]\(\tfrac{1}{2} Q Z_{5/2}\,s^{-1}\)};

  \node[anchor=east,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=magblue] at (8.10,1.98)
    {Lattice \(\tfrac{3}{8} Z_{5/2}\,s^{-1}\)};

  \node[anchor=north west,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=subgray] at (1.36,1.56)
    {Bloch limit \(2 Z_{3/2} \approx 0.1173\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.30,5.67) {(a)};

  \draw[scatver,dash dot,line width=1.45pt] (1.36,5.14) -- (1.88,5.14);
  \draw[scatver,fill=white,line width=0.9pt] (1.62,5.14) circle (1.7pt);
  \node[anchor=west,font=\scriptsize] at (1.94,5.14) {Stiffness \(s^{3/2}(1 - K_\infty/(2\tx))\)};

  \draw[violink,dotted,line width=0.95pt] (1.36,4.74) -- (1.88,4.74);
  \node[fill=violink,minimum size=3.0pt,inner sep=0pt] at (1.62,4.74) {};
  \node[anchor=west,font=\scriptsize] at (1.94,4.74) {First Born (\(Q = 1\))};

  \draw[magblue,line width=1.45pt] (1.36,4.34) -- (1.88,4.34);
  \fill[magblue] (1.62,4.34) circle (1.6pt);
  \node[anchor=west,font=\scriptsize] at (1.94,4.34) {Magnetization \(s^{3/2}(1 - 2m(s))\)};

  \draw[midgray,densely dashed,line width=0.8pt] (1.36,3.94) -- (1.88,3.94);
  \node[anchor=west,font=\scriptsize] at (1.94,3.94) {Bloch continuum law};
\end{scope}

\draw[black,line width=0.7pt] (1.22,0.95) rectangle (8.22,5.75);

\foreach \u/\lab in {0/0, 0.25/0.25, 0.50/0.50, 0.75/0.75, 1.00/1.00} {
  \pgfmathsetmacro{\tx}{1.22 + 7.00*\u}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.75) -- (\tx,5.62);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lab\)};
}
\foreach \u in {0.125, 0.375, 0.625, 0.875} {
  \pgfmathsetmacro{\tx}{1.22 + 7.00*\u}
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.75) -- (\tx,5.68);
}
\node[font=\footnotesize] at (4.72,0.22) {Dimensionless temperature \(s^{-1} = (\beta\tx)^{-1}\) (leading + next order)};

\foreach \val/\lab in {0.11/0.11, 0.12/0.12, 0.13/0.13, 0.14/0.14, 0.15/0.15, 0.16/0.16} {
  \pgfmathsetmacro{\ty}{0.95 + 96.0*(\val - 0.11)}
  \draw[black,line width=0.6pt] (1.22,\ty) -- (1.35,\ty);
  \draw[black,line width=0.6pt] (8.22,\ty) -- (8.09,\ty);
  \node[left=2pt,font=\scriptsize] at (1.22,\ty) {\(\lab\)};
}
\foreach \val in {0.115, 0.125, 0.135, 0.145, 0.155} {
  \pgfmathsetmacro{\ty}{0.95 + 96.0*(\val - 0.11)}
  \draw[black,line width=0.45pt] (1.22,\ty) -- (1.29,\ty);
  \draw[black,line width=0.45pt] (8.22,\ty) -- (8.15,\ty);
}
\node[rotate=90,font=\footnotesize] at (0.20,3.35) {Rescaled low-\(T\) deficit};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.60,5.76) {(b)};

\begin{scope}[shift={(9.65,3.32)}]
  \foreach \ix in {0,1,2,3} {
    \draw[subgray!45,line width=0.55pt] (\ix*1.02,0) -- (\ix*1.02,1.50);
    \fill[black] (\ix*1.02,0) circle (1.3pt);
    \fill[black] (\ix*1.02,1.50) circle (1.3pt);
  }
  \draw[subgray!45,densely dotted,line width=0.55pt] (-0.28,1.24) -- (0,1.24);
  \draw[subgray!45,densely dotted,line width=0.55pt] (3.06,1.24) -- (3.34,1.24);
  \foreach \ix/\yt in {0/0.30, 1/0.64, 2/0.98} {
    \draw[magblue,line width=1.15pt] (\ix*1.02,\yt) -- ({(\ix+1)*1.02},\yt);
  }
  \draw[magblue,line width=1.15pt] (3.06,1.24) -- (3.30,1.24);
  \draw[magblue,line width=1.15pt] (-0.24,1.24) -- (0,1.24);
  \draw[scatver,line width=1.35pt,->] (0,0) -- (0,0.30) -- (1.02,0.30) -- (1.02,0.64) -- (2.04,0.64) -- (2.04,0.98) -- (3.06,0.98) -- (3.06,1.24) -- (3.34,1.24);
  \draw[scatver,line width=1.35pt,->] (-0.28,1.24) -- (0,1.24) -- (0,1.47);
  \draw[subgray,->,line width=0.6pt] (-0.42,0.05) -- (-0.42,1.46);
  \node[anchor=east,font=\scriptsize,text=subgray] at (-0.46,0.75) {\(s\)};
  \node[anchor=south,font=\scriptsize\bfseries,text=subgray] at (1.53,1.58)
    {Interchange cycles (\(2^{\#C}\), \(W_C \in \Z\))};
  \node[anchor=north,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=magblue] at (1.53,-0.08)
    {\(K_\infty = \lim_L \tfrac{3}{2} A_L = \lim_{h\downarrow 0}\lim_L R_y(hV)\)};
\end{scope}

\begin{scope}[shift={(9.65,0.95)}]
  \foreach \ix in {0,1,2,3} {
    \draw[subgray!40,line width=0.5pt] (\ix*1.02,0) -- (\ix*1.02,1.26);
  }
  \foreach \iy in {0,1} {
    \draw[subgray!40,line width=0.5pt] (0,\iy*1.26) -- (3.06,\iy*1.26);
  }
  \foreach \ix in {0,1,2,3} {
    \foreach \iy in {0,1} {
      \fill[subgray!70] (\ix*1.02,\iy*1.26) circle (1.2pt);
    }
  }
  \fill[scatfill] (0.86,0.44) rectangle (2.20,0.82);
  \draw[scatver,line width=1.5pt,<->] (1.02,0.63) -- (2.04,0.63);
  \draw[magblue,->,line width=0.85pt] (0.90,0.63) -- (0.30,0.63);
  \draw[magblue,->,line width=0.85pt] (1.02,0.51) -- (1.02,0.10);
  \draw[scatver,->,line width=0.85pt] (2.16,0.63) -- (2.76,0.63);
  \draw[scatver,->,line width=0.85pt] (2.04,0.51) -- (2.04,0.10);
  \fill[magblue] (1.02,0.63) circle (3.2pt);
  \draw[scatver,fill=white,line width=1.25pt] (2.04,0.63) circle (3.2pt);

  \node[anchor=east,font=\scriptsize,text=magblue] at (0.92,0.88) {\(a\)};
  \node[anchor=west,font=\scriptsize,text=scatver] at (2.14,0.88) {\(b\)};
  \node[anchor=south,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=scatver] at (1.53,0.86) {shared bond};
  \node[anchor=south,font=\scriptsize\bfseries,text=subgray] at (1.53,1.34)
    {Two-label scattering on \(\Z^3 \setminus \{0\}\)};
  \node[anchor=north,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=scatver] at (1.53,-0.08)
    {\(Q = 1 + 2G \approx 1.64739\)};
\end{scope}
\end{tikzpicture}
\caption{Low-temperature asymptotic hierarchy and microscopic mechanism in the simple-cubic spin-\(1/2\) Heisenberg ferromagnet. (a) Rescaled leading plus next-to-leading asymptotic deficits plotted against dimensionless temperature \(s^{-1} = (\beta\tx)^{-1}\) from Theorems~\ref{thm:bloch} and~\ref{thm:dyson}. Both \(s^{3/2}(1 - 2m(s))\) (solid blue) and \(s^{3/2}(1 - K_\infty/(2\tx))\) (dash-dotted vermilion) share the exact Bloch intercept \(2Z_{3/2} = 2\zeta(3/2)/(4\pi)^{3/2} \approx 0.1173\) (dashed gray). At linear order in \(s^{-1}\), magnetization receives only the noninteracting lattice-dispersion slope \(\tfrac{3}{8}Z_{5/2} \approx 0.0113\) (blue wedge), whereas static spin stiffness acquires an additional Dyson two-magnon scattering slope \(\tfrac{1}{2}QZ_{5/2} \approx 0.0248\) (vermilion wedge, whose scattering contribution is \(64.7\%\) larger than the dotted first-Born value \(Q = 1\)), so the full stiffness slope \(-C_{\mathrm{spin}} \approx 0.0361\) is more than three times steeper than the magnetization slope. (b) Microscopic random-interchange interpretation: zero-field cycle windings \(W_C\) with weight \(2^{\#C}\) determine \(K_\infty\) after rescaling by \(3/2\) (top), while two distinguishable labels sharing one common bond when separated by \(\pm e_1\) generate the punctured-lattice occupation integral \(G\) and scattering factor \(Q = 1 + 2G\) (bottom).}
\label{fig:overview}
\end{figure}

\subsection{Summary of main results}\label{subsec:intro-summary}

Working directly on periodic simple cubic tori \(\Lambda_L = (\Z/L\Z)^3\) with the nearest-neighbor spin-exchange Hamiltonian
\begin{equation}\label{eq:intro-H}
  H_L = -\tx \sum_{\langle i,j \rangle} P_{ij},
  \qquad \tx > 0, \quad \beta > 0, \quad s = \beta \tx,
\end{equation}
where each undirected bond appears once and \(P_{ij} = 2\mathbf{S}_i \cdot \mathbf{S}_j + \half\) swaps the spins at \(i\) and \(j\), we prove seven theorems (stated precisely in Section~\ref{sec:model}) organized into four main results:

\begin{enumerate}
  \item \emph{Interchange representation and spontaneous ferromagnetic order (Sections~\ref{sec:order}--\ref{sec:stiffness-core}).}
  For every integer \(L \ge 3\) and \(\beta, \tx > 0\), the complex longitudinal-twist partition function with seam field \(\ee^{h M_z}\) equals the continuous-time random-interchange cycle generating series with cycle weight \(2^{\#C}\) at zero field, and both zero-field twist responses equal the normalized winding variance \(A_L = (\beta L)^{-1}\E_0[\sum_C W_C^2]\). Across all even side lengths \(L = 2(n+2) \ge 4\), the thermodynamic pressure \(p(s, h)\) exists for all real \(s, h\) and has right derivative \(m(s) = \partial_{h+}[p(s,h) - p(s,0)]\vert_{h=0}\) for all \(s \ge 0\). For every sufficiently large fixed \(s\), \(m(s) > 0\); total-spin radius \(J/V\) concentrates exponentially around \(m(s)\); deterministic centered box-partition observables obey all-scale and fixed-exponent concentration tails across all \(L \ge R \ge N\); and long-cycle mass fractions \(M(r)\) satisfy exponential lower and upper tails around \(2m(s)\) for every diverging cutoff \(r \to \infty\) with \(r = o(V)\). Moreover, finite-volume clock histories converge to a unique translation-invariant probability measure \(\mu\) on infinite-lattice bond-bin histories that is ergodic under every sublattice \(d\Z^3\) (\(d \ge 1\)) and produces an almost surely bijective one-period permutation for which every fixed lattice vertex is non-periodic with probability \(2m(s)\). Positive spontaneous magnetization and convergence in probability of the total-spin radius (together with volume-exponential upper radius tails and \(V/R^{5/2}\) rectangular-box concentration on even tori) were established for general spin \(S\) in~\cite{openai2026spontaneous,openai2026spherical,goel2026heisenberg}; what is new in Theorems~\ref{thm:order} and~\ref{thm:clocks} is the tunable all-scale box concentration for both parities of \(L\) and general blocks (rates \(V/R^{2+\varepsilon}\) for all \(\varepsilon \in (0, 1/2]\)), the exponential \emph{lower} tail \(C\ee^{-c L_n}\) for the total-spin radius, the two-sided exponential long-cycle mass bounds around \(2m(s)\), and the unique limiting \(d\Z^3\)-ergodic clock law \(\mu\) with non-periodic orbit probability \(2m(s)\).

  \item \emph{Vanishing longitudinal response and equivalence of the two stiffness limits (Section~\ref{sec:stiffness-core}).}
  For every sufficiently large fixed \(s\), the highest-weight longitudinal twist response \(B_L\) vanishes as \(L \to \infty\), and for every positive factorization \(\beta \tx = s\) both the zero-field winding limit rescaled by \(3/2\) and the ordered transverse seam-field limit exist, agree, and are strictly positive:
  \begin{equation}\label{eq:intro-stiff}
    K_\infty(\beta, \tx)
    = \lim_{\substack{L \to \infty \\ L\text{ even}}} \frac{3}{2}\,A_L(\beta, \tx)
    = \lim_{h \downarrow 0} \lim_{\substack{L \to \infty \\ L\text{ even}}} R_y(hV) > 0,
  \end{equation}
  where the inner volume limit exists at every fixed \(h \in (0, 1]\). Because \(R_y(0) = A_L\) in finite volume, both the \(SU(2)\) factor \(3/2\) and the limit order (\(L \to \infty\) before \(h \downarrow 0\)) are essential. Proved via revelation determinant cancellation and uniqueness of local pairings of harmonic-corrector gradients, Theorem~\ref{thm:winding} establishes strictly positive static spin stiffness and its exact \(SU(2)\) factor-\(3/2\) winding relation at fixed positive temperature, independently of the low-temperature expansions below and going beyond~\cite{openai2026spontaneous,openai2026spherical,openai2026bloch,openai2026lattice,goel2026heisenberg}.

  \item \emph{Bloch's magnetization expansion through lattice-dispersion order (Section~\ref{sec:bloch-scattering}).}
  Sending \(s \to \infty\) after the thermodynamic and zero-field limits, let \(n(s) = \sum_{j \ge 1} p_{js}(0)\) be the continuous-time simple cubic return sum and set \(Z_\alpha = \zeta(\alpha)/(4\pi)^{3/2}\). Then there exists \(C > 0\) such that for all sufficiently large \(s\),
  \begin{equation}\label{eq:intro-bloch}
    \left\lvert \frac{1}{2} - m(s) - n(s) \right\rvert \le C s^{-66/25},
    \qquad
    \left\lvert \frac{1}{2} - m(s) - \left(\frac{Z_{3/2}}{s^{3/2}} + \frac{3 Z_{5/2}}{16\,s^{5/2}}\right) \right\rvert \le C s^{-66/25},
  \end{equation}
  with a sharper \(O(s^{-43/16})\) comparison for \(\abs{\half - m(s) - n(s)}\) established in Section~\ref{subsec:bloch-upper}. Both the Bloch \(s^{-3/2}\) coefficient and the noninteracting lattice-dispersion \(s^{-5/2}\) coefficient are thus exact, with zero two-magnon interaction shift at order \(s^{-5/2}\). After matching exchange normalizations (\(s = \beta \tx = \beta S\) at \(S = 1/2\)), the leading coefficient was proved in~\cite{openai2026bloch} and both coefficients were proved in~\cite{openai2026lattice} (remainder \(o(s^{-5/2})\)) and~\cite{goel2026heisenberg} (remainder \(O(s^{-5/2 - 1/2400})\) in \(d = 3\)); what is new in Theorem~\ref{thm:bloch} is the substantially sharper power remainder \(O(s^{-66/25})\) (and \(O(s^{-43/16})\) in Section~\ref{subsec:bloch-upper}), together with the fixed-positive-field estimate~\eqref{eq:nu-bound} used in the stiffness expansion.

  \item \emph{Static spin-stiffness expansion and direct isolation of \(Q\) (Sections~\ref{sec:twotag}--\ref{sec:dyson-expansion}).}
  Let \(I = 3\langle D^{-1} \rangle - 1\) and \(x = \langle (\cos k_1 - \cos k_2)^2 / (2D) \rangle\) for \(D(k) = 3 - \sum_{a=1}^3 \cos k_a\) on \((0, \pi]^3\), and set \(Q = 1 + \tfrac{2}{3}I + \tfrac{4x}{3(1-x)}\). We prove that \(1 + 2G = Q\), where \(G\) is the total continuous-time axial contact occupation time of two distinguishable interchange labels on the punctured lattice \(\Z^3 \setminus \{0\}\), summed over the two initial axial separations \(\pm e_1\), and that uniformly over all positive factorizations \(\beta \tx = s\) for sufficiently large \(s\),
  \begin{equation}\label{eq:intro-dyson}
    2 - \frac{K_\infty(\beta, \tx)}{\tx} - 4\left(\frac{1}{2} - m(s)\right)
    = \frac{Q\,Z_{5/2}}{s^{5/2}} + E_3,
    \qquad
    \frac{K_\infty(\beta, \tx)}{2\tx}
    = 1 - \frac{2 Z_{3/2}}{s^{3/2}} + \frac{C_{\mathrm{spin}}}{s^{5/2}} + E_4,
  \end{equation}
  with \(C_{\mathrm{spin}} = -2(\tfrac{3}{16} + \tfrac{Q}{4}) Z_{5/2}\) and explicit remainder bounds \(\abs{E_3}, \abs{E_4} \le s^{-13/5}\) (Figure~\ref{fig:overview}(a)). The first identity cancels both the Bloch \(s^{-3/2}\) and lattice-dispersion \(s^{-5/2}\) contributions to isolate \(Q\) directly from two thermodynamic observables, and under the hydrodynamic identification \(D_{\mathrm{sw}} = \rho_s / m\) with \(\rho_s = K_\infty/4\)~\cite{hh1969}, yields the spin-wave stiffness softening ratio \(K_\infty / (4\tx m(s)) = 1 - \tfrac{Q}{2} Z_{5/2} s^{-5/2} + O(s^{-13/5})\). Finally, kernel-checked integer recurrences and adjoint rational certificates enclose both \(Q\) and \(C_{\mathrm{spin}}\) in exact decimal intervals of width \(10^{-20}\):
  \begin{align}
    Q &\in [1.64739265821251824292,\; 1.64739265821251824293], \label{eq:intro-cert} \\
    C_{\mathrm{spin}} &\in [-0.03609781634012143635,\; -0.03609781634012143634]. \notag
  \end{align}
  Theorems~\ref{thm:twotag} and~\ref{thm:dyson} go beyond the magnetization and free-energy expansions of~\cite{openai2026lattice,goel2026heisenberg} by proving that Dyson's two-magnon scattering factor \(Q\) enters the static spin stiffness at order \(s^{-5/2}\), isolating \(Q\) directly from \(4m(s) - K_\infty/\tx\) with an explicit unit-prefactor error \(\le s^{-13/5}\) uniformly over all positive factorizations \(\beta \tx = s\), identifying \(Q = 1 + 2G\) with a microscopic two-tag occupation time on \(\Z^3 \setminus \{0\}\), and enclosing both \(Q\) and \(C_{\mathrm{spin}}\) in certified intervals of width \(10^{-20}\).
\end{enumerate}

All seven main theorems have been formally verified from first principles in Lean~4.36.0 and Mathlib~\cite{lean4,mathlib}, using only Lean's three standard axioms in the proof graph, with zero floating-point approximations and no unverified external physics hypotheses; the companion Lean~4 formalization is publicly archived at \url{https://github.com/takkyu2/heisenberg-dyson-lean} (Zenodo: \url{https://doi.org/10.5281/zenodo.25695973}), and Appendix~\ref{app:verification} provides the complete theorem concordance, module map, and dual-kernel verification summary. Section~\ref{sec:discussion} interprets the hydrodynamic softening relation, discusses experimental and numerical tests, and outlines open problems.

\section{Model Formulation}\label{sec:model}

This section fixes the finite-volume spin-\(1/2\) Heisenberg Hamiltonian, the twisted partition functions, the random-interchange clock law, and the exact statements of our seven main theorems.

\subsection{Twisted exchange Hamiltonians}\label{subsec:model-ham}

For any positive integer \(L\), let \(\Lambda_L = (\Z/L\Z)^3\) be the three-dimensional simple cubic torus of volume \(V = L^3\), and let \(E_L = \Lambda_L \times \{0, 1, 2\}\) index the \(3L^3\) positively oriented nearest-neighbor bonds. For each bond \(e = (i, a) \in E_L\), let \(\tau(e) = i + e_a \in \Lambda_L\) be its forward endpoint and let \(\pi_e \in \mathrm{Sym}(\Lambda_L)\) be the transposition swapping \(i\) and \(\tau(e)\). Whenever \(L \ge 3\), every undirected nearest-neighbor pair in \(\Lambda_L\) appears exactly once in \(E_L\). Thermodynamic limits below are taken along the sequence of all even side lengths starting at four,
\begin{equation}\label{eq:side-seq}
  L_n = 2(n + 2), \qquad n \in \Nat = \{0, 1, 2, \dots\}.
\end{equation}

Spin configurations are maps \(\sigma : \Lambda_L \to \{\downarrow, \uparrow\}\) with Pauli charges \(q(\uparrow) = +1\) and \(q(\downarrow) = -1\), spanning the \(2^{L^3}\)-dimensional complex Hilbert space \(\mathcal{H}_L \cong \C^{\{\downarrow,\uparrow\}^{\Lambda_L}}\). Let \(\sigma_i^x, \sigma_i^y, \sigma_i^z\) denote the Pauli matrices acting on site \(i\) (with \(\sigma^y \lvert \uparrow \rangle = \ii \lvert \downarrow \rangle\), \(\sigma^y \lvert \downarrow \rangle = -\ii \lvert \uparrow \rangle\), i.e., matrix entries \(Y_{\uparrow\downarrow} = -\ii\) and \(Y_{\downarrow\uparrow} = \ii\)). The nearest-neighbor exchange operator \(P_e\) acts on basis vectors by \((P_e)_{\tau, \sigma} = \mathbf{1}_{\{\tau = \sigma \circ \pi_e\}}\), and the total \(z\)-magnetization and seam-field operator are
\begin{equation}\label{eq:Mz-field}
  M_z = \frac{1}{2} \sum_{i \in \Lambda_L} \sigma_i^z,
  \qquad
  F_L(h) = \exp(h M_z),
  \qquad h \in \C.
\end{equation}
Thus magnetic charges in \(M_z\) are \(\pm 1/2\), with eigenvalues in \([-V/2, V/2]\). For exchange coupling \(\tx > 0\), inverse temperature \(\beta > 0\), and dimensionless exchange time \(s = \beta \tx\), the zero-field Hamiltonian is
\begin{equation}\label{eq:HL}
  H_L(\tx) = -\tx \sum_{e \in E_L} P_e.
\end{equation}
In standard spin-\(1/2\) notation \(\mathbf{S}_i = \half \boldsymbol{\sigma}_i\), whenever \(L \ge 2\) (so the endpoints \(i\) and \(\tau(e)\) are distinct) we have \(P_e = 2\mathbf{S}_i \cdot \mathbf{S}_{\tau(e)} + \half\), and hence \(H_L(\tx) = -2\tx \sum_{e} \mathbf{S}_i \cdot \mathbf{S}_{\tau(e)} - \half \tx \abs{E_L}\).

To measure the spin stiffness along coordinate axis \(0\), define for each bond \(e = (i, a) \in E_L\) and site \(j \in \Lambda_L\) the signed axis-\(0\) step
\begin{equation}\label{eq:step-def}
  \mathrm{step}(e, j)
  = \mathbf{1}_{\{a = 0\}}\bigl(\mathbf{1}_{\{j = i\}} - \mathbf{1}_{\{j = \tau(e)\}}\bigr) \in \{-1, 0, 1\}.
\end{equation}
For a complex twist angle \(\theta \in \C\), set \(\varphi_L(\theta) = \ii \theta / L\). The longitudinal (\(z\)-axis) and transverse (\(y\)-axis) Peierls-twisted Hamiltonians use Pauli generators (charges \(\pm 1\)):
\begin{align}
  \bigl(H_z(L, \tx, \theta)\bigr)_{\tau, \sigma}
  &= -\tx \sum_{e \in E_L} \mathbf{1}_{\{\tau = \sigma \circ \pi_e\}}
     \exp\!\left(\varphi_L(\theta) \sum_{j \in \Lambda_L} q(\sigma_j)\,\mathrm{step}(e, j)\right), \label{eq:Hz-def} \\
  H_y(L, \tx, \theta)
  &= -\tx \sum_{e \in E_L} P_e \bigotimes_{j \in \Lambda_L} \exp\!\bigl(\varphi_L(\theta)\,\mathrm{step}(e, j)\,\sigma_j^y\bigr). \label{eq:Hy-def}
\end{align}
Inserting the vacuum prefactor \(v_L(s) = \ee^{-\abs{E_L} s}\) (which matches the continuous-time Poisson normalization and cancels from normalized responses) and placing the seam field \(F_L(h)\) once at the seam, define for any operator \(B\) and \(T\) on \(\mathcal{H}_L\)
\begin{align}
  Z_L(\beta, \tx; B, T) &= v_L(\beta\tx)\,\Tr\bigl(B\,\ee^{-\beta T}\bigr), \notag \\
  R_a(L, \beta, \tx; c)
  &= -\frac{1}{\beta L}\,\mathrm{Re}\!\left.\frac{\partial_\theta^2 Z_L\bigl(\beta, \tx; F_L(c/V), H_a(L, \tx, \theta)\bigr)}{Z_L\bigl(\beta, \tx; F_L(c/V), H_a(L, \tx, 0)\bigr)}\right|_{\theta = 0}
  \label{eq:Z-R-def}
\end{align}
for \(a \in \{y, z\}\) and \(c \in \R\). Because \eqref{eq:Hz-def}--\eqref{eq:Hy-def} twist by Pauli matrices \(\sigma^a = 2 S^a\) rather than \(S^a\), the curvature \(R_a\) is four times the spin-generator stiffness \(\rho_s\) (so \(K_\infty / (2\tx) \to 1\) as \(s \to \infty\), matching \(\rho_s(0) = \tx/2 = J_{\mathrm{ex}} S^2\) for \(J_{\mathrm{ex}} = 2\tx\) and \(S = 1/2\)). Note also that \(H_y(L, \tx, \theta)\) fails to commute with \(M_z\) for generic nonzero \(\theta\) (for instance, whenever \(\theta \notin \pi L \Z\)), so the single seam insertion \(F_L(c/V)\) outside \(\ee^{-\beta H_y}\) is kept fixed throughout.

\subsection{Random-interchange representation}\label{subsec:model-interchange}

A finite chronological exchange history on \(\Lambda_L\) is a pair \(\omega = (k, w)\) with \(k \in \Nat\) and \(w : \{0, \dots, k-1\} \to E_L\). Applying the bond transpositions in chronological order produces a permutation \(\pi(\omega) \in \mathrm{Sym}(\Lambda_L)\) together with a lifted integer axis-\(0\) displacement \(d(\omega, i) \in \Z\) for each starting site \(i \in \Lambda_L\), defined recursively by \((\pi, d) = (\mathrm{id}, 0)\) for \(k = 0\) and
\begin{equation}\label{eq:path-rec}
  \pi(e \cdot w) = \pi(w) \circ \pi_e,
  \qquad
  d(e \cdot w, i) = \mathrm{step}(e, i) + d(w, \pi_e(i)).
\end{equation}
For each orbit (cycle) \(C\) of \(\pi(\omega)\) with cardinality \(\abs{C}\), the summed lifted displacement \(\sum_{i \in C} d(\omega, i)\) is divisible by \(L\) whenever \(L \ge 3\); we denote its integer winding number by
\begin{equation}\label{eq:wind-def}
  W_C(\omega) = \frac{1}{L} \sum_{i \in C} d(\omega, i) \in \Z,
  \qquad \sum_C W_C(\omega) = 0.
\end{equation}
Assigning each history the integrated rate-\(1\) Poisson prior \(p_{L, s}(\omega) = v_L(s)\,s^k / k!\), following the exchange-word cycle expansion originating with Handscomb~\cite{handscomb1964} and formulated in continuous time by Powers and T\'oth~\cite{powers1976,toth1993}, the zero-field two-color cycle mass is \(m_{L, s}(\omega) = p_{L, s}(\omega)\,2^{\#C(\omega)}\), with normalizer \(\mathcal{Z}_L(s) = \sum_\omega m_{L, s}(\omega)\) and probability measure \(\mu_{L, s}(\omega) = m_{L, s}(\omega) / \mathcal{Z}_L(s)\). The zero-field normalized winding variance is
\begin{equation}\label{eq:AL-def}
  A_L(\beta, \tx) = \frac{1}{\beta L} \sum_\omega \mu_{L, \beta\tx}(\omega) \sum_C W_C(\omega)^2.
\end{equation}

For any \(s, h \in \R\), define the finite-volume free-energy (pressure) density, its thermodynamic limit along even sides \(L_n = 2(n+2)\), the shifted pressure, and the spontaneous magnetization by
\begin{align}
  p_L(s, h) &= \frac{1}{L^3} \log \mathrm{Re}\,\Tr\exp\!\left(h M_z + s \sum_{e \in E_L} P_e\right), \notag \\
  p(s, h) &= \lim_{n \to \infty} p_{L_n}(s, h),
  \qquad
  \phi_s(h) = p(s, h) - p(s, 0),
  \label{eq:pressure-mag-def}
\end{align}
and \(m(s) = \partial_{h+} \phi_s(0)\). The two candidate thermodynamic stiffnesses are
\begin{equation}\label{eq:K-trans-def}
  K_\infty(\beta, \tx) = \lim_{n \to \infty} \frac{3}{2}\,A_{L_n}(\beta, \tx),
  \qquad
  \Upsilon_{\mathrm{tr}}(\beta, \tx, h) = \lim_{n \to \infty} R_y(L_n, \beta, \tx; h L_n^3).
\end{equation}
For total-spin concentration and longitudinal response, let \(S^2 = S^- S^+ + M_z^2 + M_z\) be the total-spin Casimir operator on \(\mathcal{H}_L\) (where \(S^\pm = \sum_{i \in \Lambda_L} S_i^\pm\)). For each eigenvalue \(r\) of \(S^2\), set \(J(r) = (\sqrt{1 + 4r} - 1)/2\) and let \(\Pi_L(r)\) be the spectral projector onto the eigenspace \(\{S^2 = r\}\). Writing \(W_{L, s} = \exp(s \sum_e P_e)\) and \(P_L^{\mathrm{hw}}(r) = \Pi_L(r)\,\mathbf{1}_{\{M_z = J(r)\}}\) for the highest-weight projector, define the total-spin radius tail and the dimensionless highest-weight longitudinal response (\(\beta = 1, \tx = s\)) by
\begin{align}
  \mathrm{Tail}_L^{\mathrm{rad}}(s, d)
  &= \sum_{r \in \mathrm{Spec}(S^2)} \mathbf{1}_{\{\abs{J(r)/L^3 - m(s)} > d\}}
     \frac{\mathrm{Re}\,\Tr\bigl(\Pi_L(r)\,W_{L, s}\bigr)}{\mathrm{Re}\,\Tr(W_{L, s})}, \label{eq:rad-tail-def} \\
  B_L(s)
  &= \sum_{r \in \mathrm{Spec}(S^2)} \bigl(2 J(r) + 1\bigr)\,
     \frac{\mathrm{Re}\bigl(-\partial_\theta^2 Z_L(1, s; P_L^{\mathrm{hw}}(r), H_z(L, s, \theta))\vert_{\theta = 0}\bigr)}{L\,\mathcal{Z}_L(s)}. \label{eq:BL-def}
\end{align}
In the zero-field spin marginal \(\nu_{L, s}(\sigma) = \mathcal{Z}_L(s)^{-1} \sum_\omega p_{L, s}(\omega)\,\mathbf{1}_{\{\sigma \circ \pi(\omega)^{-1} = \sigma\}}\), a deterministic function \(f : \Lambda_L \to [-1, 1]\) is called an \emph{\(R\)-box-centered test} if there exists a partition \(\mathcal{U}\) of \(\Lambda_L\) into disjoint blocks \(D \in \mathcal{U}\) such that every block has cardinality \(\abs{D} \ge R^3 / 8\), lifted coordinatewise diameter at most \(4R\) (for all \(x, y \in D\) there exists \(v \in \Z^3\) with \(\abs{v_a} \le 4R\) and \(x + v \equiv y \pmod L\)), and zero sum \(\sum_{i \in D} f(i) = 0\). For any \(r \in \Nat\), the \emph{long-cycle mass fraction} of a history \(\omega\) is \(M_L(\omega, r) = L^{-3} \sum_{\abs{C} \ge r} \abs{C}\).

To formulate the infinite-volume stationary clock law, let \(\mathrm{Bond} = \Z^3 \times \{0, 1, 2\}\), let \(\mathrm{Bin} = \{(j, k) : j \in \Nat,\; 0 \le k \le j\}\) index the \(j + 1\) equal subintervals of \([0, s]\), and let \(\Omega = \{0, 1\}^{\mathrm{Bond} \times \mathrm{Bin}}\) with its product \(\sigma\)-algebra and \(\Z^3\)-translations \(\theta_v\) (\(v \in \Z^3\)). For a torus side \(L\) and partition number \(q \ge 1\), the finite-volume Markov evolution updates the pair \((\pi, S) \in \mathrm{Sym}(\Lambda_L) \times \mathcal{P}(\{0, \dots, q-1\} \times E_L)\) over \(q\) consecutive time intervals of length \(s/q\), recording each bond that rings in fine bin \(i \in \{0, \dots, q-1\}\) and composing \(\pi_e\) on the left. Projecting fine bin indices via the quotient map \(\mathrm{bin}_{q, j+1}(i) = \lfloor i / d \rfloor\) when \(d = q / (j + 1) \in \Nat\) (and \(\mathrm{bin}_{q, j+1}(i) = 0\) if \((j + 1) \nmid q\)), the finite-volume readout \(\omega_S \in \Omega\) takes the logical disjunction over all fine bins belonging to the coarse bin \((j, k)\):
\begin{equation}\label{eq:read-bin}
  \omega_S(e, (j, k))
  = \mathbf{1}\bigl\{\exists i \in \{0, \dots, q - 1\} : \mathrm{bin}_{q, j+1}(i) = k \text{ and } (i, e \bmod L) \in S\bigr\},
\end{equation}
which for \((j + 1) \mid q\) tests whether the torus projection of bond \(e\) rings in at least one fine subinterval \(k d \le i < (k + 1) d\) (so \((j, k) = (0, 0)\) detects any mark over the entire period \([0, s]\)). Weighting the final permutation by \(2^{\#C(\pi)}\) and dividing by \(\mathcal{Z}_L(s)\) defines the finite-volume expectation \(\mathcal{E}_{L, q, s}(F)\) of any cylinder observable \(F : \Omega \to \R\) depending on finitely many coordinates. Given \(\omega \in \Omega\) and a dyadic level \(n \in \Nat\) (\(q = 2^n\)), tracking a vertex \(v \in \Z^3\) sequentially across the \(2^n\) dyadic bins by stepping along a fixed deterministic choice among the incident ringing bonds (if any exist in that bin, and staying put otherwise) produces a finite-resolution image \(V_n(\omega, v) \in \Z^3\).

Finally, for the low-temperature expansions, let \(\langle f \rangle = \pi^{-3} \int_{(0, \pi]^3} f(k)\,\dd^3 k\), let \(D(k) = 3 - (\cos k_1 + \cos k_2 + \cos k_3)\), and define the simple cubic heat kernel (rate \(1\) per directed coordinate step, total rate \(6\)) and its return and nearest-neighbor bond-difference sums:
\begin{align}
  p_t(a) &= \left\langle \ee^{-2t D(k)} \prod_{r=1}^3 \cos(a_r k_r) \right\rangle, \qquad
  g(t) = p_t(0) - p_t(e_1), \label{eq:heat-def} \\
  n(s) &= \sum_{j = 1}^\infty p_{j s}(0), \qquad
  \mathcal{B}(s) = \sum_{j = 1}^\infty g(j s). \label{eq:nbond-def}
\end{align}
Define the punctured-lattice integrals, scattering constant, Riemann zeta normalization, and asymptotic coefficients:
\begin{align}
  I &= 3 \left\langle \frac{1}{D(k)} \right\rangle - 1, \qquad
  x = \left\langle \frac{(\cos k_1 - \cos k_2)^2}{2 D(k)} \right\rangle, \qquad
  Q = 1 + \frac{2}{3} I + \frac{4x}{3(1 - x)}, \label{eq:IQx-def} \\
  Z_\alpha &= \frac{\zeta(\alpha)}{(4\pi)^{3/2}}, \qquad
  C_{\mathrm{scat}} = -\frac{Q Z_{5/2}}{2}, \qquad
  C_{\mathrm{spin}} = -2\!\left(\frac{3}{16} + \frac{Q}{4}\right)\! Z_{5/2}. \label{eq:Z-coeff-def}
\end{align}
For two distinguishable labels at \(a, b \in \Z^3\) evolving under common rate-\(1\) nearest-neighbor exchange clocks (so the shared bond rings only once when \(a\) and \(b\) are adjacent), uniformizing at rate \(12\) yields the discrete step operator
\begin{equation}\label{eq:twotag-step}
  (\mathcal{P} f)(a, b)
  = f(a, b) + \frac{1}{12} \sum_{\norm{v}_1 = 1}
    \begin{cases}
      f(b, a) - f(a, b), & a + v = b, \\
      f(a + v, b) + f(a, b - v) - 2 f(a, b), & a + v \ne b.
    \end{cases}
\end{equation}
Starting from the axial adjacency indicator \(\chi(a, b) = \mathbf{1}_{\{a - b = -e_1\}} + \mathbf{1}_{\{a - b = e_1\}}\), the continuous-time axial contact probability and total occupation time are
\begin{equation}\label{eq:visit-G-def}
  \mathrm{visit}_t(a, b) = \sum_{k = 0}^\infty \ee^{-12t} \frac{(12t)^k}{k!} (\mathcal{P}^k \chi)(a, b),
  \qquad
  G = \int_0^\infty \bigl(\mathrm{visit}_t(e_1, 0) + \mathrm{visit}_t(-e_1, 0)\bigr)\,\dd t.
\end{equation}

\subsection{Main theorems}\label{subsec:model-theorems}

All seven theorems below follow directly from the finite-dimensional definitions of Sections~\ref{subsec:model-ham}--\ref{subsec:model-interchange}.

\begin{theorem}[Interchange representation and zero-field response]\label{thm:exchange}
For every integer \(L \ge 3\) and all \(\beta, \tx > 0\) (with \(s = \beta\tx\)):
\begin{enumerate}
  \item \(H_z(L, \tx, 0) = H_y(L, \tx, 0) = H_L(\tx)\), and for all \(h \in \R\), \(h M_z + s \sum_{e \in E_L} P_e = h M_z - \beta H_L(\tx)\).
  \item Both \(p_{L, s}\) and \(\mu_{L, s}\) sum to \(1\) over all finite histories, and \(\mathcal{Z}_L(s) = v_L(s)\,\Tr(\ee^{-\beta H_L(\tx)})\).
  \item For all complex \(h, \theta \in \C\), the longitudinal twisted partition function has the convergent cycle generating expansion
  \begin{equation}\label{eq:thm1-cycles}
    Z_L\bigl(\beta, \tx; F_L(h), H_z(L, \tx, \theta)\bigr)
    = \sum_{k = 0}^\infty v_L(s)\frac{s^k}{k!}
      \sum_{w \in E_L^k} \prod_{C} \bigl(\ee^{u_C} + \ee^{-u_C}\bigr),
  \end{equation}
  where \(u_C = \half h \abs{C} + \ii \theta W_C(k, w)\).
  \item At zero field, both twist curvatures coincide with the normalized winding variance:
  \begin{equation}\label{eq:thm1-resp}
    R_z(L, \beta, \tx; 0) = R_y(L, \beta, \tx; 0) = A_L(\beta, \tx)
    = \sum_\omega \mu_{L, s}(\omega) \sum_C \left(\frac{W_C(\omega)}{\sqrt{\beta L}}\right)^{\!2}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Spontaneous magnetization and macroscopic concentration]\label{thm:order}
The following hold without any external ordering assumption:
\begin{enumerate}
  \item For every \(s, h \in \R\), \(\lim_{n \to \infty} p_{L_n}(s, h) = p(s, h)\). For every \(s \ge 0\), \(\phi_s\) is right-differentiable at \(0\) with derivative \(m(s) = \partial_{h+}\phi_s(0)\). For every \(L \ge 1\), the total-spin Casimir \(S^2\) is Hermitian.
  \item For every sufficiently large fixed \(s \in \R\):
  \begin{enumerate}
    \item \emph{Spontaneous order:} \(m(s) > 0\).
    \item \emph{All-scale and fixed-exponent box concentration:} there exist \(C > 0\) and an integer \(N \ge 4\) such that for every integer \(L \ge R \ge N\) (even or odd) and every \(R\)-box-centered test \(f : \Lambda_L \to [-1, 1]\), writing \(D_f(\sigma) = \half \sum_{i \in \Lambda_L} f(i) q(\sigma_i)\),
    \begin{equation}\label{eq:thm2-box-all}
      \nu_{L, s}\!\left(\abs{D_f} > \frac{C L^3}{\log(1/b)}\right) \le 2 \exp\!\left(-\frac{b^2 L^3}{R^2}\right)
      \qquad \text{for all } b \in (0, 1) \text{ with } b^4 R \ge 1,
    \end{equation}
    and consequently, for all \(\varepsilon \in (0, 1/2]\),
    \begin{equation}\label{eq:thm2-box-eps}
      \nu_{L, s}\!\left(\abs{D_f} > \frac{2 C L^3}{\varepsilon \log R}\right) \le 2 \exp\!\left(-\frac{L^3}{R^{2+\varepsilon}}\right).
    \end{equation}
    \item \emph{Long-cycle mass tails:} for every \(\varepsilon > 0\), there exist \(C, c > 0\) such that for all sufficiently large \(n\) and all integers \(r \ge 1\),
    \begin{equation}\label{eq:thm2-mass-lo}
      \mu_{L_n, s}\bigl(M_{L_n}(\omega, r) < 2m(s) - \varepsilon\bigr)
      \le C \exp\!\bigl(-c \min(L_n, L_n^3 / r)\bigr),
    \end{equation}
    and there exist \(c' > 0\) and \(r_0 \ge 1\) such that for all sufficiently large \(n\) and all \(r \ge r_0\),
    \begin{equation}\label{eq:thm2-mass-hi}
      \mu_{L_n, s}\bigl(M_{L_n}(\omega, r) > 2m(s) + \varepsilon\bigr)
      \le \exp(-c' L_n^3).
    \end{equation}
    \item \emph{Total-spin radius concentration:} for every \(d > 0\), there exist \(C, c > 0\) such that for all sufficiently large \(n\),
    \begin{equation}\label{eq:thm2-rad}
      \mathrm{Tail}_{L_n}^{\mathrm{rad}}(s, d) \le C \exp(-c L_n).
    \end{equation}
  \end{enumerate}
\end{enumerate}
\end{theorem}

\paragraph{Relation to earlier ordering and concentration results.}
In the unit-coupling normalization \(H = -\sum_{\{i, j\}} \mathbf{S}_i \cdot \mathbf{S}_j\), OpenAI~\cite[Theorem~1.1]{openai2026spontaneous} proved the existence of a translation-invariant spontaneously magnetized zero-field KMS state in all dimensions \(d \ge 3\) for every fixed spin \(S \in \{\half, 1, \tfrac{3}{2}, \dots\}\). In three dimensions, positivity of the right derivative of the pressure at zero field at sufficiently low temperature and convergence in probability \(J_L/V \to m\) (with \(\E[J_L(J_L + 1)]/V^2 \to m^2\)) on even tori were proved in OpenAI~\cite[Theorem~1.1 and eq.~(8.4)]{openai2026spherical} (with a volume-exponential upper tail on pp.~45--46), and extended to \(d \ge 3\) and symmetric finite-range ferromagnetic couplings generating \(\Z^d\) by Goel~\cite[Theorem~1.4 and eqs.~(F.34)--(F.35)]{goel2026heisenberg}. Likewise, the earlier box-concentration bounds~\cite[Proposition~5.2]{openai2026spherical} and~\cite[eq.~(F.17)]{goel2026heisenberg} hold for rectangular partitions across all sufficiently large scales on even tori with exponential rate \(V/R^{5/2}\) in three dimensions. For spin \(1/2\), Theorem~\ref{thm:order} provides a self-contained proof (formally verified in Lean~4 alongside Theorems~\ref{thm:clocks}--\ref{thm:dyson}) and contributes three quantitative strengthenings: (i) the tunable box-concentration bounds~\eqref{eq:thm2-box-all}--\eqref{eq:thm2-box-eps}, allowing both parities of \(L\), general size- and diameter-bounded blocks, and rates \(V/R^{2+\varepsilon}\) for every \(\varepsilon \in (0, 1/2]\) (reproducing the earlier exponent at \(\varepsilon = 1/2\) and improving it for \(\varepsilon < 1/2\)); (ii) the exponential \emph{lower} tail in~\eqref{eq:thm2-rad} at rate \(\ee^{-c L_n}\) for the total-spin radius; and (iii) the two-sided exponential long-cycle mass bounds~\eqref{eq:thm2-mass-lo}--\eqref{eq:thm2-mass-hi} around \(2m(s)\), which serve as direct inputs to Theorems~\ref{thm:clocks} and~\ref{thm:winding}.

\begin{theorem}[Stationary clock law and non-periodic density]\label{thm:clocks}
For every sufficiently large fixed \(s \in \R\), there exists a unique Borel probability measure \(\mu\) on \(\Omega\) such that for every cylinder observable \(F : \Omega \to \R\),
\begin{equation}\label{eq:thm3-limit}
  \lim_{n \to \infty} \mathcal{E}_{L_n, n!, s}(F) = \int_\Omega F(\omega)\,\dd\mu(\omega).
\end{equation}
Moreover:
\begin{enumerate}
  \item \(\mu\) is invariant under every \(\Z^3\)-translation \(\theta_v\) (\(v \in \Z^3\)) and ergodic under every sublattice \(d\Z^3\) (\(d \ge 1\)): any measurable \(E \subset \Omega\) with \(\theta_{d v}^{-1}(E) = E\) \(\mu\)-a.e.\ for all \(v \in \Z^3\) satisfies \(\mu(E) \in \{0, 1\}\).
  \item There exists a map \(p : \Omega \to (\Z^3 \to \Z^3)\) with \(\omega \mapsto p(\omega, v)\) measurable for each \(v \in \Z^3\) such that, for \(\mu\)-almost every \(\omega\), \(p(\omega, \cdot)\) is a bijection of \(\Z^3\) and for every \(v \in \Z^3\) there exists \(N(\omega, v) \in \Nat\) with \(V_n(\omega, v) = p(\omega, v)\) for all \(n \ge N(\omega, v)\).
  \item For every vertex \(v \in \Z^3\), the probability that \(v\) is non-periodic under \(p(\omega, \cdot)\) equals
  \begin{equation}\label{eq:thm3-density}
    \mu\bigl(\{\omega \in \Omega : v \notin \mathrm{Per}(p(\omega, \cdot))\}\bigr) = 2 m(s).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Vanishing longitudinal response and spin winding stiffness]\label{thm:winding}
For every sufficiently large fixed \(s \in \R\):
\begin{enumerate}
  \item The highest-weight longitudinal twist response vanishes in the thermodynamic limit:
  \begin{equation}\label{eq:thm4-BL}
    \lim_{n \to \infty} B_{L_n}(s) = 0.
  \end{equation}
  \item For every \(\beta, \tx > 0\) with \(\beta \tx = s\), the thermodynamic spin stiffness \(K_\infty(\beta, \tx)\) is strictly positive, the rescaled zero-field winding variance converges to \(K_\infty(\beta, \tx)\), the fixed-field transverse response converges for every \(h \in (0, 1]\) to \(\Upsilon_{\mathrm{tr}}(\beta, \tx, h)\), and the rescaled zero-field winding limit agrees with the ordered transverse limit:
  \begin{equation}\label{eq:thm4-agree}
    K_\infty(\beta, \tx)
    = \lim_{n \to \infty} \frac{3}{2}\,A_{L_n}(\beta, \tx)
    = \lim_{h \downarrow 0} \Upsilon_{\mathrm{tr}}(\beta, \tx, h)
    = \lim_{h \downarrow 0} \lim_{n \to \infty} R_y(L_n, \beta, \tx; h L_n^3) > 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Bloch low-temperature magnetization expansion]\label{thm:bloch}
There exists a constant \(C > 0\) such that for all sufficiently large \(s \in \R\), both infinite series \(n(s) = \sum_{j \ge 1} p_{j s}(0)\) and \(\mathcal{B}(s) = \sum_{j \ge 1} g(j s)\) converge absolutely, and the spontaneous magnetization deficit satisfies
\begin{align}
  \left\lvert \frac{1}{2} - m(s) - n(s) \right\rvert &\le \frac{C}{s^{66/25}}, \label{eq:thm5-return} \\
  \left\lvert \frac{1}{2} - m(s) - \left(\frac{Z_{3/2}}{s^{3/2}} + \frac{3 Z_{5/2}}{16\,s^{5/2}}\right) \right\rvert &\le \frac{C}{s^{66/25}}. \label{eq:thm5-bloch}
\end{align}
\end{theorem}
The proof establishes the sharper exponent \(43/16 = 2.6875 > 66/25 = 2.64\) in~\eqref{eq:thm5-return} (Section~\ref{subsec:bloch-upper}), together with the fixed-positive-field estimate~\eqref{eq:nu-bound} used in Section~\ref{sec:dyson-expansion}.

\paragraph{Relation to earlier Bloch-expansion results.}
For spin \(1/2\), the identity \(P_{ij} = 2\mathbf{S}_i \cdot \mathbf{S}_j + \half\) matches the unit-coupling Hamiltonian \(H_{S, N} = -\sum_{\{x, y\}} \mathbf{S}_x \cdot \mathbf{S}_y\) when \(2\tx = 1\), so our dimensionless inverse temperature \(s = \beta\tx\) equals \(\beta S\) (and an energy-valued magnetic field \(H\) corresponds to dimensionless \(h = \beta H\) in~\eqref{eq:pressure-mag-def}). Under this identification, \(Z_{3/2} = \zeta(3/2)/(8\pi^{3/2})\) and \(\tfrac{3}{16} Z_{5/2} = 3\zeta(5/2)/(128\pi^{3/2})\). The leading \(s^{-3/2}\) term is a specialization of OpenAI~\cite[Theorem~1.1]{openai2026bloch} (for general spin \(S\) and generating finite-range ferromagnetic couplings in three dimensions), while both magnetization coefficients and agreement with \(n(s)\) up to \(o(s^{-5/2})\) were proved for every fixed spin \(S\) on the nearest-neighbor cubic lattice by OpenAI~\cite[Theorem~1.1 and Corollary~1.2]{openai2026lattice}. Goel~\cite[Theorem~1.3(2) and Proposition~4.2]{goel2026heisenberg} extended the two-term expansion uniformly in nonnegative field to all \(d \ge 3\), all spins \(S \in \{\half, 1, \tfrac{3}{2}, \dots\}\), and symmetric finite-range ferromagnetic couplings generating \(\Z^d\), obtaining remainder \(O(\beta^{-(d+2)/2 - \sigma'})\) for all \(0 < \sigma' < \sigma = 1/(800 d)\) (and, as noted after his Theorem~1.1, the full exponent \(\sigma = 1/2400\) in \(d = 3\) for the two-term expansion itself, giving \(O(s^{-5/2 - 1/2400})\) at zero field). What is new in Theorem~\ref{thm:bloch} (for \(S = 1/2\)) is the sharper explicit power remainder \(O(s^{-66/25}) = O(s^{-5/2 - 7/50})\) in both~\eqref{eq:thm5-return} and~\eqref{eq:thm5-bloch}, the still sharper \(O(s^{-43/16}) = O(s^{-5/2 - 3/16})\) comparison proved in Section~\ref{subsec:bloch-upper}, and the fixed-positive-field counterpart~\eqref{eq:nu-bound}, which supply the exponent margin past \(13/5 = 2.60\) needed for the unit-prefactor error bound in Theorem~\ref{thm:dyson}.

\begin{theorem}[Two-tag scattering identity and certified intervals]\label{thm:twotag}
For the simple cubic dispersion \(D(k) = 3 - (\cos k_1 + \cos k_2 + \cos k_3)\) and two-tag interchange dynamics~\eqref{eq:twotag-step}--\eqref{eq:visit-G-def}:
\begin{enumerate}
  \item \(1/D\) is integrable on \((0, \pi]^3\), and the anisotropy integral satisfies \(0 < x < 1\).
  \item For all \(a \ne b \in \Z^3\) and \(t \ge 0\), \(0 \le \mathrm{visit}_t(a, b) \le 1\); the function \(t \mapsto \mathrm{visit}_t(e_1, 0) + \mathrm{visit}_t(-e_1, 0)\) is integrable on \((0, \infty)\), and its integral \(G\) satisfies the exact identity
  \begin{equation}\label{eq:thm6-id}
    1 + 2G = Q = 1 + \frac{2}{3}I + \frac{4x}{3(1 - x)}.
  \end{equation}
  \item The scattering contribution satisfies \(C_{\mathrm{scat}} = -Q Z_{5/2}/2 < 0\), and the scattering constant \(Q\) and full \(s^{-5/2}\) spin-stiffness coefficient \(C_{\mathrm{spin}} = -2(\tfrac{3}{16} + \tfrac{Q}{4}) Z_{5/2}\) obey the certified closed-interval bounds of width \(10^{-20}\):
  \begin{align}
    1.64739265821251824292 &\le Q \le 1.64739265821251824293, \label{eq:thm6-Q} \\
    -0.03609781634012143635 &\le C_{\mathrm{spin}} \le -0.03609781634012143634. \label{eq:thm6-Cspin}
  \end{align}
\end{enumerate}
\end{theorem}

\begin{theorem}[Dyson spin-stiffness expansion and direct isolation of \(Q\)]\label{thm:dyson}
For all sufficiently large \(s \in \R\), uniformly over all positive factorizations \(\beta, \tx > 0\) with \(\beta\tx = s\), we have \(K_\infty(\beta, \tx) > 0\) together with all four asymptotic bounds with unit prefactor:
\begin{align}
  \left\lvert \frac{K_\infty(\beta, \tx)}{2\tx} - \bigl(1 - 2n(s) - 2 Q \mathcal{B}(s)\bigr) \right\rvert &\le \frac{1}{s^{13/5}}, \label{eq:thm7-gas} \\
  \left\lvert \frac{K_\infty(\beta, \tx)}{2\tx} - \bigl(2m(s) - 2 Q \mathcal{B}(s)\bigr) \right\rvert &\le \frac{1}{s^{13/5}}, \label{eq:thm7-mag} \\
  \left\lvert 2 - \frac{K_\infty(\beta, \tx)}{\tx} - \left(4\!\left(\frac{1}{2} - m(s)\right) + \frac{Q Z_{5/2}}{s^{5/2}}\right) \right\rvert &\le \frac{1}{s^{13/5}}, \label{eq:thm7-iso} \\
  \left\lvert \frac{K_\infty(\beta, \tx)}{2\tx} - \left(1 - \frac{2 Z_{3/2}}{s^{3/2}} + \frac{C_{\mathrm{spin}}}{s^{5/2}}\right) \right\rvert &\le \frac{1}{s^{13/5}}. \label{eq:thm7-full}
\end{align}
\end{theorem}

\subsection{Scope boundaries}\label{subsec:model-scope}

To delineate the exact boundary of what is proved here, we note six problems that lie outside the scope of Theorems~\ref{thm:exchange}--\ref{thm:dyson}:
\begin{itemize}
  \item \emph{Individual cycle-length statistics and equal-length pairs:} while Theorem~\ref{thm:order}(2c) controls the macroscopic long-cycle mass fraction \(M_{L_n}(\omega, r)\) around \(2m(s)\), we do not prove single-integer cycle-length asymptotics, equal-length pair correlation identities, or Poisson--Dirichlet convergence of ordered macroscopic cycle lengths~\cite{guw2011}.
  \item \emph{Contour phases and conditional winding laws:} we do not construct a contour-phase expansion or prove a conditional Gaussian law for macroscopic cycle windings.
  \item \emph{Uncolored interchange (\(M = 1\)):} all thermodynamic results concern the two-color (\(M = 2\)) spin-\(1/2\) measure \(\mu_{L, s}\) with cycle weight \(2^{\#C}\); the unweighted (\(M = 1\)) random-interchange process is not treated.
  \item \emph{Explicit critical temperature and threshold constants:} all low-temperature statements hold for all sufficiently large \(s\) without claiming an explicit numerical lower bound \(s_0\) or estimating the Curie point \(s_c\).
  \item \emph{Corrector uniqueness up to constants:} the harmonic-corrector uniqueness lemma used in Theorem~\ref{thm:winding} identifies gradients tested against bounded local one-step observables rather than potential values up to additive constants or general infinite-volume Gibbs states.
  \item \emph{Higher asymptotic orders:} we do not address terms beyond \(s^{-5/2}\), such as Dyson's \(O(s^{-4})\) interaction term in the spontaneous magnetization~\cite{dyson1956b}.
\end{itemize}

\section{Spontaneous Ferromagnetic Order}\label{sec:order}

This section outlines the proof of Theorems~\ref{thm:exchange} and~\ref{thm:order}. The argument proceeds purely inside the fixed-temperature framework without relying on any heat-kernel expansion or prior ferromagnetic ordering assumption: finite-volume trace identities lead to the thermodynamic pressure and right derivative \(m(s)\), adaptive seam exposure and multiaffine stability establish \(m(s) > 0\) with an initial \(O(s^{-3/2})\) upper bound on \(\half - m(s)\), complex zero-free strips upgrade transverse variance bounds to all-scale box concentration, replica comparisons with open-boundary disk contractions control the total-spin Casimir radius \(J/V\), and loop-field pressure bounds together with short-window permutation thinning yield the two-sided long-cycle mass tails around \(2m(s)\). The pinning, multiaffine-stability, and adaptive-exposure arguments are closely related to~\cite[Secs.~3--4]{openai2026spontaneous} and~\cite[Sec.~2]{openai2026bloch}, while the zero-free strip, box-concentration, and replica-comparison techniques parallel~\cite[Secs.~5--7]{openai2026spherical} and~\cite[Appendix~F]{goel2026heisenberg}; the quantitative strengthenings obtained here for spin \(1/2\) are detailed immediately after Theorem~\ref{thm:order}.

\subsection{Thermodynamic pressure}\label{subsec:order-pressure}

For \(L \ge 3\), every undirected nearest-neighbor bond of \(\Lambda_L\) is uniquely represented in \(E_L\), and expanding the trace \(\Tr(F_L(h)\exp(-\beta H_z(L, \tx, \theta)))\) into chronological words \(\omega = (k, w)\) multiplies each configuration \(\sigma\) fixed by \(\pi(\omega)\) by \(\prod_C \exp(q(\sigma\vert_C)(h\abs{C}/2 + \ii\theta W_C))\), where the \(h\abs{C}/2\) contribution comes from the seam-field insertion \(F_L(h)\). Summing over the two independent spin values on each cycle \(C\) gives the absolutely convergent cycle generating series~\eqref{eq:thm1-cycles}. At \(h = \theta = 0\), this yields \(\mathcal{Z}_L(s) = v_L(s)\Tr(\ee^{-\beta H_L(\tx)})\), normalizing both \(p_{L, s}\) and \(\mu_{L, s}\). At fixed finite volume, differentiating~\eqref{eq:thm1-cycles} twice in real \(\theta\) under the sum (justified by Poisson moments) cancels cross-cycle terms by spin-flip symmetry, while rotating the spin quantization axis maps the zero-field transverse twist \(H_y\) into \(H_z\), proving \(R_z(L, \beta, \tx; 0) = R_y(L, \beta, \tx; 0) = A_L(\beta, \tx)\).

For the thermodynamic pressure~\eqref{eq:pressure-mag-def}, tiling the torus \(\Lambda_{NL}\) by \(N^3\) disjoint copies of \(\Lambda_L\) cuts exactly \(3 N^3 L^2\) oriented bonds. Because adding or removing a single exchange term \(s P_e\) shifts \(\log\Tr\exp(\cdot)\) by at most \(\abs{s}\) independently of field and volume, comparing \(\Lambda_{NL}\) with \(N^3\) decoupled copies of \(\Lambda_L\) gives the explicit surface bound
\begin{equation}\label{eq:pressure-surface}
  \abs{p_{NL}(s, h) - p_L(s, h)} \le \frac{6\abs{s}}{L},
  \qquad
  \abs{p_L(s, h) - p(s, h)} \le \frac{6\abs{s}}{L}.
\end{equation}
Hence \(\{p_{L_n}(s, h)\}_{n \ge 0}\) is Cauchy for every \(s, h \in \R\). Since each \(p_L(s, h)\) is convex and even in \(h\) with slope in \([-1/2, 1/2]\), the shifted pressure \(\phi_s(h) = p(s, h) - p(s, 0)\) is convex and symmetric with a well-defined right derivative \(m(s) = \partial_{h+}\phi_s(0) \in [0, 1/2]\) for every \(s \ge 0\). Moreover, for every \(\varepsilon > 0\) and every sufficiently small \(h > 0\), the finite-volume magnetization \(m_L(s, h) = \partial_h p_L(s, h)\) stays within \(\varepsilon\) of \(m(s)\) for all sufficiently large even \(L\), establishing the strict order of limits (\(L \to \infty\) before \(h \downarrow 0\)).

\subsection{Adaptive seam exposure}\label{subsec:order-exposure}

The central algebraic engine of the fixed-temperature proof is an exact determinant averaging theorem for independent exchange clocks. On the single-label space \(\R^{\Lambda_L}\), each bond transposition matrix \(F_e\) satisfies \(\mathrm{rank}(F_e - I) \le 1\). Consequently, for any compatible matrices \(D, P, Q\), the functional \(X \mapsto \det(D + P X Q)\) is affine along every rank-one update \(X \mapsto F_e X\). For the continuous-time generator \(G = \sum_{e \in E_L} (F_e - I)\), the entire function \(f_P(t) = \ee^{\abs{E_L} t} \det(D + P \ee^{t G} Q)\) solves \(f'_P(t) = \sum_{e \in E_L} f_{P F_e}(t)\), and term-by-term Taylor integration yields
\begin{equation}\label{eq:det-clock}
  \E_{p_{L, s}}\bigl[\det(D + P U(\omega) Q)\bigr] = \det\!\bigl(D + P \ee^{s G} Q\bigr),
\end{equation}
without requiring nonsingularity of \(D + P X Q\). When a finite network of exchanges and killing gates is closed on an interior set of vertices, the constant coefficient \(\det(I - X_{\mathrm{int}})\) is identically the indicator that no closed cycle lies entirely inside the interior; augmenting by one external port and taking a Schur complement gives the exact two-port first-arrival resolvent identity \((1 - z)^2 [(1 - z K)^{-1}]_{ij} / z\) for distinct ports \(i \ne j\) and \(0 < z < 1\).

Under the cycle-weighted measure at positive field \(h > 0\), write \(z = \ee^{-h} \in (0, 1)\) and \(q = 1 - z\). Introducing independent auxiliary seam pins at each site with probability \(q\) under the auxiliary prior forces every pinned cycle to spin up (weight \(1\)), while every cycle avoiding all pins retains two spin colors (weight \(2\)); integrating out the auxiliary pins reproduces the exact cycle weights \(1 + z^{\abs{C}}\) (up to the overall factor \(\ee^{hV/2}\)), so conditioned on a permutation under the color-weighted law, each cycle of length \(\ell\) is exposed independently with probability \(2 z^\ell / (1 + z^\ell)\). Adaptively exposing the union \(B \subset \Lambda_L\) of all cycles that avoid the pins leaves the complementary sites \(H = \Lambda_L \setminus B\) (the \emph{holes}, i.e., sites belonging to pinned cycles) governed conditionally by the unconditioned prior exchange law on the free hole-to-hole bonds multiplied by the single no-interior-cycle determinant indicator. Because each exposed cycle receives spin down with probability \(1/2\), the expected exposed density satisfies
\begin{equation}\label{eq:exposed-mag}
  \frac{1}{V}\,\E_{L, s, h}\bigl[\abs{B}\bigr] = 1 - 2 m_L(s, h).
\end{equation}

\subsection{Positive magnetization via multiaffine stability}\label{subsec:order-spontaneous}

To control the probability that test sites fall into the exposed set \(B\) without assuming independence under the cycle-weighted law, we prove that the multiaffine wire polynomial encoding input and output port colorings is half-plane stable in the sense of Borcea, Br\"and\'en, and Liggett~\cite{bbl2009}. Stability is preserved under each bond-exchange interval and under wire closure (handling vanishing top coefficients directly without invoking normal-family theorems), yielding Rayleigh determinant inequalities and conditional negative dependence for sparse collections of test pins.

For a finite test set \(T\) of cardinality \(K\) on the dynamic hole environment, discrete-time heat smoothing across a finite number of sweeps decomposes squared-norm decay into local bond differences. On boxes containing sufficiently dense connected hole paths, a discrete Poincar\'e and Nash inequality bounds the smoothed point mass by the inverse diffusive volume, while failed local geometry is controlled by sparse binary-tree obstructions via negative dependence. Crucially, the exact first-return energy identity contains a negative dissipation term that absorbs both forward and backward smoothing energies, leaving the leading heat-kernel contribution \(O(A K / k^3)\) (at smoothing scale \(k\)), the spatial constant mode \(O(K^2 / ((1 - z) V))\), finite-step discretization losses, and geometric exception probabilities.

Partitioning all sufficiently large dimensionless inverse temperatures \(s\) into overlapping dyadic brackets \(2^{80} u^8 \le s \le 2^{88} u^8\) (\(u = 2^i\)), bootstrapping the sparse-pin bound into the one-point return estimate yields an exposed-site upper bound scaling as \(u^{-12}\). Passing first to continuous time at fixed \((L, s, h)\), then sending \(L_n \to \infty\) at fixed \(h > 0\) (which annihilates the \(O(1/((1 - z)V))\) constant mode), and finally taking \(h \downarrow 0\) establishes a quantitative ferromagnetic lower bound:

\begin{proposition}[Initial spontaneous magnetization bound]\label{prop:spontaneous}
There exists a constant \(C_{\mathrm{mag}} > 0\) such that for every sufficiently large real \(s\),
\begin{equation}\label{eq:spontaneous-coarse}
  m(s) \ge \frac{95}{192} > 0,
  \qquad
  0 \le \frac{1}{2} - m(s) \le \frac{C_{\mathrm{mag}}}{s^{3/2}}.
\end{equation}
\end{proposition}

\subsection{Macroscopic concentration}\label{subsec:order-concentration}

Equipped with Proposition~\ref{prop:spontaneous}, the three macroscopic concentration theorems in Theorem~\ref{thm:order}(2) follow in sequence:

\paragraph{All-scale box concentration.}
Let \(f : \Lambda_L \to [-1, 1]\) be \(R\)-box-centered with partition \(\mathcal{U}\) and \(N \le R \le L\). Setting the auxiliary seam-pin probability to \(q = (b/R)^2\) for \(b \in (0, 1)\) with \(b^4 R \ge 1\), the transverse two-point insertion expresses the variance of \(D_f = \half \sum_i f(i) q(\sigma_i)\) through the discounted resolvent \(v = q (I - z U)^{-1} f_H\) restricted to the holes. Because the one-period transition kernel \(U\) is doubly stochastic, \(\abs{v} \le 1\) and the summed squared transition differences are \(O(q V)\). Extending this local difference bound across all blocks of \(\mathcal{U}\) and combining with the fair-color average on exposed cycles gives the transverse variance bound \(2 q\,\E[D_f^2] \le K_s b V\). To upgrade this second-moment control to exponential tails, we establish a complex-field zero-free strip \(\abs{\mathrm{Im}\, u} < 8\) for the transverse partition function (in the spirit of Lee--Yang and Asano~\cite{leeyang1952,asano1970}), using a Harnack-type cumulant comparison on the strip to bound the cumulant generating function of \(q D_f / 64\) from the variance at the origin out to real argument \(\log(1/b)/8\) (in contrast to the origin-centered disk used for the longitudinal replica comparison below). Transferring the bound back to zero field and applying Markov's inequality to \(\pm f\) yields~\eqref{eq:thm2-box-all}; specializing to \(b = R^{-\varepsilon/2}\) gives~\eqref{eq:thm2-box-eps} for all \(\varepsilon \in (0, 1/2]\), valid across all integer side lengths \(L \ge R \ge N\) (and along any common spin axis by zero-field \(SU(2)\) rotational invariance).

\paragraph{Total-spin Casimir concentration.}
The Casimir operator \(S^2 = S^- S^+ + M_z^2 + M_z\) commutes with \(H_L(\tx)\) and is Hermitian on every torus \(\Lambda_L\), with eigenvalues \(J(J + 1)\); inside each zero-field multiplet of total spin \(J\), the ladder recurrence forces the magnetic levels \(M_z \in \{-J, \dots, J\}\) to carry equal Gibbs weight regardless of energy degeneracy. The upper tail \(J/V > m(s) + d\) decays at volume exponential rate directly from the pressure upper bound at highest weight \(M_z = J\). Ruling out the lower tail \(J/V < m(s) - d\) requires a separate two-replica comparison: we compare the log-partition increment \(P_1(x)\) of a single system under a weak perturbation of strength \(t > 0\) against the supporting line \(\ell(x) = \tfrac{1}{4} - m^2 + m x\) on \(1 \le x \le 4\). If any highest-weight sector with \(J/V \le m - d\) carried weight at least \(\ee^{-a L}\) (with \(a > 0\) fixed small prior to \(L\)), then \(P_1(m/2)/(t V)\) would be at least \(\ell(m/2) + d m / 2 - 4\epsilon\). Controlling the coupled two-replica trace via variational free-energy inequalities, box concentration~\eqref{eq:thm2-box-all}, and open-boundary disk contractions shows by the maximum modulus principle that this excess is incompatible with the linear bound near \(x = 2\). Summing over the polynomial number of total-spin levels and multiplet degeneracies yields \(\mathrm{Tail}_{L_n}^{\mathrm{rad}}(s, d) \le C \ee^{-c L_n}\).

\paragraph{Long-cycle mass tails.}
Set \(\rho = 2m(s)\) and \(M(r) = M_L(\omega, r)\). For the upper tail~\eqref{eq:thm2-mass-hi}, applying the pointwise lower bound \(\exp(h V M(r)/2 - V \log 2 / r) \le \prod_C \cosh(h\abs{C}/2) = w_h / w_0\) on the ratio of unnormalized positive-field to zero-field cycle weights and comparing with the thermodynamic pressure yields volume-rate exponential decay \(\exp(-c' V)\) for all \(r \ge r_0(s, \varepsilon)\). For the lower tail~\eqref{eq:thm2-mass-lo}, conditioned on a history \(\omega\) the spin sum over short cycles (\(\abs{C} < r\)) has conditional mean square at most \(r V\), while short-window exchange insertions construct nonnegative local permutation weights on finite boxes preserving shared boundary edges via inclusion-exclusion thinning. Because a local permutation supported on at most \(C_0\) sites decreases \(M(r)\) by at most \(C_0 r / V\), tilting by \(\exp(-\lambda M(r))\) with \(\lambda = \kappa \min(L, V/r)\) and \(\kappa C_0 \le \log 2\) keeps the insertion weight ratio bounded by \(2\). Combining the short-cycle variance bound, box concentration, and the total-spin lower tail~\eqref{eq:thm2-rad} yields~\eqref{eq:thm2-mass-lo} simultaneously for all positive integers \(r \ge 1\).

\section{Thermodynamic Spin Stiffness}\label{sec:stiffness-core}

Continuing inside the fixed-temperature framework at any sufficiently large fixed \(s\), this section presents the proofs of Theorems~\ref{thm:clocks} and~\ref{thm:winding}. First, local correlation bounds yield a unique \(d\Z^3\)-ergodic infinite-volume clock measure \(\mu\) whose almost surely bijective one-period map assigns each fixed vertex non-periodic probability \(2m(s)\). Second, angular-momentum identities and a revelation determinant cancellation force the highest-weight longitudinal response \(B_{L_n}(s)\) to vanish, while harmonic-corrector gradient uniqueness equates the zero-field rescaled winding variance \(\lim_n \tfrac{3}{2} A_{L_n}\) with the ordered transverse limit \(\lim_{h \downarrow 0} \lim_n R_y(L_n, \beta, \tx; h L_n^3)\) and establishes strict positivity \(K_\infty(\beta, \tx) > 0\) independently of any low-temperature asymptotic series.

\subsection{Sublattice-ergodic clock measure}\label{subsec:core-clocks}

To control spatial correlations between local bond-bin cylinder events under the two-color weight \(2^{\#C}\), we apply a two-cut stability argument: variables are assigned simultaneously to unselected colors entering open ports and selected colors leaving them. Whenever two separated port groups match their expected color counts, conditional Rayleigh inequalities apply to both events; whenever counts differ, at least one colored path must connect the two groups, whose total weight is dominated by a nonnegative kernel summed over space. Expanding forced-open switches by finite differences and bounding higher moments gives a partition-independent Cauchy bound of order \(O_{s, h, F}(1/L)\) comparing local expectations on even tori of side lengths \(L \le L'\) at any fixed field \(h \in (0, 1]\) once the local support of \(F\) fits inside \(\Lambda_L\), without requiring \(L \mid L'\).

Transferring the local limit from small positive \(h\) down to \(h = 0\) uses the fact that, conditioned on the final permutation \(\pi(\omega)\), the likelihood ratio between the field-\(h\) and zero-field clock laws depends only on the cycle lengths of \(\pi(\omega)\). Combining the long-cycle mass lower tail~\eqref{eq:thm2-mass-lo} with pressure secants eliminates exceptional permutations uniformly on \([0, h]\) for sufficiently small \(h > 0\). Hence finite-volume cylinder expectations \(\mathcal{E}_{L_n, n!, s}(F)\) converge for every cylinder observable \(F\) (using \(q = n!\) time bins so that every fixed bin denominator \(j + 1\) eventually divides \(q\)). By weak compactness of the space of Borel probability measures on the compact product space \(\Omega = \{0, 1\}^{\mathrm{Bond} \times \mathrm{Bin}}\) and uniqueness determined by cylinder expectations, this produces a unique \(\Z^3\)-translation-invariant Borel probability measure \(\mu\) satisfying~\eqref{eq:thm3-limit}.

To establish ergodicity under every sublattice \(d\Z^3\) (\(d \ge 1\)), consider box averages of a cylinder observable along translates in \(d\Z^3\). Choosing independent sign weights across \(N\) disjoint boxes introduces a combinatorial factor of \(2^N\), which is absorbed into the positive-field exponential concentration rate before taking the local volume limit at fixed box width and then sending the box size to infinity. The resulting \(L^1\) convergence of sublattice averages implies \(\mu(E) \in \{0, 1\}\) for every \(\theta_{d v}\)-invariant measurable set \(E\).

\subsection{Infinite-volume permutation orbits}\label{subsec:core-orbit}

Under \(\mu\), tracking a vertex \(v \in \Z^3\) across \(q = 2^n\) equal dyadic bins monitors at most \(42\) bonds incident to the current site and its six nearest neighbors during each bin, moving at most one step per bin. A discrepancy between level \(n\) and level \(n + 1\) requires at least two marks among those monitored bonds in the same bin of duration \(s / 2^n\) (including repeated marks on the same bond), and summing the single-level error across both resolutions bounds the probability of \(V_n(\omega, v) \ne V_{n+1}(\omega, v)\) by \(\frac{3}{2}(4s \cdot 42)^2 / 2^n\). Since \(\sum_{n \ge 0} 2^{-n} < \infty\), the Borel--Cantelli lemma implies that for \(\mu\)-almost every \(\omega\) and every \(v \in \Z^3\), the finite-resolution image \(V_n(\omega, v)\) stabilizes for all \(n \ge N(\omega, v)\) to a limit \(p(\omega, v)\). Finite-volume injectivity passes to \(\mu\)-a.e.\ injectivity of \(p(\omega, \cdot)\), and \(\Z^3\)-translation invariance forces the expected in-degree of every vertex to equal \(1\), ensuring \(\mu\)-a.e.\ surjectivity as well.

By finite-step orbit tracking and the two-sided long-cycle mass tails~\eqref{eq:thm2-mass-lo}--\eqref{eq:thm2-mass-hi}, the probability that a fixed vertex \(v\) belongs to an orbit of length at least \(r\) converges as \(L_n \to \infty\) and then \(r \to \infty\) to \(2m(s)\), proving~\eqref{eq:thm3-density}. Crucially, when one simultaneously observes local clocks and exposed-site indicators \(B\) in finite volume, each cycle of length \(\ell\) is exposed independently with probability \(2\ee^{-h\ell}/(1 + \ee^{-h\ell})\) conditioned on the permutation; joint local convergence of clocks and hole indicators therefore holds along even torus sequences \(L \to \infty\) with \(h \to 0\), \(h L^3 \to \infty\), and compatible bin refinements (every fixed bin denominator eventually dividing \(q\)), whereas fixing \(h = 0\) first would expose every finite-volume cycle with probability \(1\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (0.95,0.95) rectangle (7.25,5.55);

  \draw[magblue,densely dashed,line width=1.15pt,domain=0:1,samples=40]
    plot ({0.95 + 6.30*\x},{0.95 + 4.60*0.58*\x*\x*\x});
  \draw[magblue,densely dashed,line width=1.15pt,domain=0:1,samples=40]
    plot ({0.95 + 6.30*\x},{0.95 + 4.60*0.88*\x*\x*\x});
  \draw[magblue,->,line width=1.1pt] (6.36,3.26) -- (5.84,2.50);
  \draw[magblue,->,line width=1.0pt] (6.80,3.22) -- (6.68,3.96);

  \draw[scatver,line width=1.35pt,->] (5.25,3.96) -- (1.07,3.96);
  \draw[scatver,line width=1.35pt,->] (5.25,4.54) -- (1.07,4.54);
  \draw[scatver,line width=1.65pt,->] (1.01,4.54) -- (1.01,1.08);
  \fill[scatver] (1.01,3.96) circle (1.8pt);
  \fill[scatver] (1.01,4.54) circle (1.8pt);
  \node[anchor=west,font=\fontsize{6.4pt}{7.5pt}\selectfont,text=scatver,align=left] at (1.76,5.08)
    {Inward route: \(L \to \infty\) at fixed \(h \in (0, 1]\),\\[-1pt]
     then \(h \downarrow 0\)};

  \node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont\bfseries,text=magblue,align=left] at (1.24,3.26)
    {Supremum of ordered filters\\[-1pt]
     {\normalfont (\(h \to 0,\; hL^3 \to \infty\)):}\\[-1pt]
     {\normalfont unique gradient \(\Rightarrow K_\infty\)}};

  \node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont,text=magblue,align=left] at (1.24,2.14)
    {Outward route:\\[-1pt]\(c = hL^3\) large, even \(L \to \infty\)};
  \draw[magblue,->,line width=0.65pt] (4.68,2.04) -- (5.16,1.98);

  \draw[violink,dash dot,line width=1.45pt] (0.95,1.00) -- (7.25,1.00);
  \draw[violink,fill=white,line width=0.95pt] (0.98,1.00) circle (2.2pt);
  \node[anchor=south east,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=violink,align=right] at (7.16,1.05)
    {\(h = 0\)\\[-1pt]\(R_y(0) = A_L\)\\[-1pt]\(\to \tfrac{2}{3} K_\infty\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.08,5.48) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (0.95,0.95) rectangle (7.25,5.55);

\foreach \tx/\lab in {0.95/0, 2.525/{}, 4.10/{}, 5.675/{}, 7.25/{\tfrac{1}{4}}} {
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.55) -- (\tx,5.42);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lab\)};
}
\node[font=\footnotesize] at (4.10,0.24) {Inverse side length \(L^{-1}\) (even \(L \ge 4\))};

\foreach \ty/\lab in {0.95/0, 2.10/{}, 3.25/{0.5}, 4.40/{}, 5.55/1} {
  \draw[black,line width=0.6pt] (0.95,\ty) -- (1.08,\ty);
  \draw[black,line width=0.6pt] (7.25,\ty) -- (7.12,\ty);
  \node[left=2pt,font=\scriptsize] at (0.95,\ty) {\(\lab\)};
}
\node[rotate=90,font=\footnotesize] at (0.24,3.25) {External field \(h\)};

\begin{scope}
  \clip (10.45,0.95) rectangle (15.25,5.55);

  \fill[scatfill] (13.556,0.95) rectangle (13.838,5.55);
  \fill[magfill!75] (13.838,0.95) rectangle (15.25,5.55);

  \draw[scatver,densely dashed,line width=0.95pt] (13.556,0.95) -- (13.556,5.55);
  \draw[magblue,line width=0.95pt] (13.838,0.95) -- (13.838,5.55);

  \draw[subgray,line width=1.15pt] (10.45,1.26) -- (10.732,1.26);
  \fill[subgray] (10.732,1.26) circle (2.0pt);

  \draw[scatver,line width=1.25pt] (10.45,1.72) -- (13.556,1.72);
  \draw[scatver,fill=white,line width=1.0pt] (13.556,1.72) circle (2.1pt);

  \draw[magblue,line width=1.35pt] (10.45,2.18) -- (13.838,2.18);
  \fill[magblue] (13.838,2.18) circle (2.1pt);

  \draw[magblue,line width=1.05pt] (10.45,2.64) -- (13.866,2.64);
  \fill[magblue] (13.866,2.64) circle (1.85pt);

  \draw[magblue,line width=1.05pt] (10.45,3.10) -- (13.909,3.10);
  \fill[magblue] (13.909,3.10) circle (1.85pt);

  \draw[magblue,line width=1.05pt] (10.45,3.56) -- (13.951,3.56);
  \fill[magblue] (13.951,3.56) circle (1.85pt);

  \draw[magblue,line width=1.05pt] (10.45,4.02) -- (13.979,4.02);
  \fill[magblue] (13.979,4.02) circle (1.85pt);

  \draw[violink,line width=1.15pt] (10.45,4.48) -- (14.085,4.48);
  \fill[violink] (14.085,4.48) circle (1.95pt);

  \draw[magblue,line width=1.15pt] (10.45,4.94) -- (14.968,4.94);
  \fill[magblue] (14.968,4.94) circle (1.95pt);

  \node[anchor=north west,font=\fontsize{6.3pt}{7.3pt}\selectfont\bfseries,text=magblue] at (13.90,5.48)
    {\(>\!13/5\)};
  \node[anchor=north east,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=scatver] at (13.49,5.48)
    {\(5/2\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (10.55,5.48) {(b)};
\end{scope}

\draw[black,line width=0.7pt] (10.45,0.95) rectangle (15.25,5.55);

\foreach \a/\lab in {1.5/1.5, 2.0/2.0, 2.5/2.5, 3.0/3.0} {
  \pgfmathsetmacro{\tx}{10.45 + 4.80*(\a - 1.4)/1.7}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.55) -- (\tx,5.42);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lab\)};
}
\foreach \a in {1.75, 2.25, 2.75} {
  \pgfmathsetmacro{\tx}{10.45 + 4.80*(\a - 1.4)/1.7}
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.55) -- (\tx,5.48);
}
\node[font=\footnotesize] at (12.85,0.24) {Inverse power \(\alpha\) in \(s^{-\alpha}\)};

\foreach \ty/\lbl/\col in {
  1.26/{Bloch leading (\(3/2\))}/subgray,
  1.72/{Dyson \& lattice (\(5/2\))}/scatver,
  2.18/{Stiffness target (\(13/5\))}/magblue,
  2.64/{Crossing \& lag (\(261/100\))}/subgray,
  3.10/{Two-label collision (\(21/8\))}/subgray,
  3.56/{Exposed density (\(66/25\))}/subgray,
  4.02/{Half-period (\(53/20\))}/subgray,
  4.48/{Sharp Bloch (\(43/16\))}/violink,
  4.94/{Heat-kernel tail (\(3\))}/subgray} {
  \draw[black,line width=0.5pt] (10.45,\ty) -- (10.56,\ty);
  \draw[black,line width=0.5pt] (15.25,\ty) -- (15.14,\ty);
  \node[anchor=east,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=\col] at (10.38,\ty) {\lbl};
}
\end{tikzpicture}
\caption{Ordered limit routes and asymptotic error hierarchy. (a) Plane of inverse side length \(L^{-1}\) and external field \(h\) (insertion \(\ee^{h M_z}\)). Along the zero-field axis \(h = 0\) (dash-dotted violet), \(R_y(0) = A_L \to \tfrac{2}{3} K_\infty\), missing the \(SU(2)\) isotropy factor \(3/2\). The harmonic-corrector proof compares the two ordered filters directly via their supremum: the outward route (dashed blue curves \(c = hL^3\) fixed and large, then even \(L \to \infty\), matching \(\tfrac{3}{2} A_L\) without asserting a separate fixed-\(c\) limit) and the inward route (solid vermilion arrows: even \(L \to \infty\) at fixed \(h \in (0, 1]\), then \(h \downarrow 0\)), both satisfying \(h \to 0\) and \(hL^3 \to \infty\) and converging to \(K_\infty > 0\). (b) Exact inverse powers \(\alpha\) in \(s^{-\alpha}\) proved for each signal and normalized error source across Sections~\ref{sec:bloch-scattering}--\ref{sec:dyson-expansion} (matching Table~\ref{tab:budget}): every remainder exponent strictly exceeds \(13/5 = 2.60\) (solid blue line), clearing the \(5/2 = 2.50\) lattice-dispersion and Dyson scattering scale (dashed vermilion line).}
\label{fig:limits}
\end{figure}

\subsection{Vanishing longitudinal twist response}\label{subsec:core-longitudinal}

Set \(\beta = 1\) and \(\tx = s\) (physical units are restored by dividing by \(\beta\)). Using \(SU(2)\) spin-rotation invariance and the exact selection rule that a first-order twist insertion shifts the total-spin quantum number \(J\) by at most \(1\), angular-momentum multiplet decomposition yields two thermodynamic relations:
\begin{itemize}
  \item For every fixed total seam field \(c > 0\),
  \begin{equation}\label{eq:isotropic-sum}
    \lim_{n \to \infty} \bigl(R_z(L_n, 1, s; c) + 2 R_y(L_n, 1, s; c) - 3 A_{L_n}(1, s)\bigr) = 0.
  \end{equation}
  \item Along the outward limit (taking \(c\) large first, then all sufficiently large even \(L_n\)), the longitudinal seam response approaches the highest-weight response: \(R_z(L_n, 1, s; c) - B_{L_n}(s) \to 0\).
\end{itemize}
Equation~\eqref{eq:isotropic-sum} explains the exact factor \(3/2\) in Theorem~\ref{thm:winding}: once the longitudinal response along the field axis vanishes (\(R_z \to 0\)), the two transverse twist axes share the full isotropic zero-field sum \(3 A_L\), leaving \(R_y \sim \tfrac{3}{2} A_L\).

To prove that \(R_z\) and \(B_{L_n}\) indeed vanish, we evaluate the longitudinal twist directly by a revelation determinant identity. Fix a closed-cycle union \(D\) (the spin-down cycles) and sum over all unions \(F\) of remaining cycles, setting \(B = D \sqcup F\). Introducing a real tilt \(y\) coupled to axis-\(0\) displacements \(d(F)\) and cycle displacements \(\ell_C\), the weighted sum over \(F\) satisfies the exact cancellation
\begin{equation}\label{eq:rev-cancel}
  \sum_{F} z^{\abs{B}} \ee^{y d(F)} \prod_{C \not\subset B} \bigl(1 - z^{\abs{C}} \ee^{y \ell_C}\bigr) = z^{\abs{D}}.
\end{equation}
Writing \(r(y)\) for the ratio of the unexposed determinant at real tilt \(y\) to its strictly positive value at \(y = 0\) (\(0 \le z < 1\)), truncating on the exposed density leaves the truncated expectation of \(2 r'(0)^2 - r''(0)\). Controlling stopped trajectories and real-tilt quadratic forms removes the discretization step at fixed \((c, L)\) and then sends \(L_n \to \infty\) at fixed large \(c\), leaving a residual of order \(O_s(1/c)\). Taking \(c \to \infty\) proves~\eqref{eq:thm4-BL} (\(B_{L_n}(s) \to 0\)) together with the outward limits \(R_z(L_n, 1, s; c) \to 0\) and \(R_y(L_n, 1, s; c) - \tfrac{3}{2} A_{L_n}(1, s) \to 0\).

\subsection{Positivity via harmonic correctors}\label{subsec:core-corrector}

To show that \(\tfrac{3}{2} A_{L_n}\) converges and agrees with the inward limit \(\lim_{h \downarrow 0} \lim_{n \to \infty} R_y(L_n, 1, s; h L_n^3)\), we refresh the hole-to-hole exchange clocks independently while keeping every bond incident to the time-evolving exposed trajectory \(B(t)\) fixed. This produces an updated permutation with the exact same exposed image. Letting \(i\) be a uniform starting site, \(j\) its refreshed arrival site, \(d\) its axis-\(0\) lifted displacement (zero on exposed sites), \(U\) the refreshed one-period hole transition kernel, and \(b_i = \E_i[d]\), the discounted corrector equation \(F = b + z U F\) has a unique solution for every \(h > 0\) (\(z = \ee^{-h}\)). By determinant evaluation of the refreshed clocks, the physical transverse response \(R_y(L, 1, s; h V)\) equals the mesh limit of the variational functional
\begin{equation}\label{eq:variational-T}
  T = \langle d^2 + 2 z d F_j \rangle
    = \langle (d + z F_j - F_i)^2 \rangle + (1 - z^2) \langle F_i^2 \rangle,
\end{equation}
which immediately obeys the gradient energy bound \(\langle (F_j - F_i)^2 \rangle \le 3 (T + \langle d^2 \rangle)\). At each fixed \(h \in (0, 1]\), expanding \(F = \sum_{k \ge 0} z^k U^k b\) and truncating after finite lag with geometric tail \(O(z^{k+1}/(1 - z))\) proves existence of the inner thermodynamic limit \(\Upsilon_{\mathrm{tr}}(\beta, \tx, h)\).

Because the truncation error diverges as \(h \downarrow 0\), equating the outward and inward limits requires working along the supremum of the two ordered filters (outward: \(c = h V\) large, then even \(L \to \infty\); inward: even \(L \to \infty\) at fixed \(h \in (0, 1]\), then \(h \downarrow 0\); Figure~\ref{fig:limits}(a)). Along this joined ordered filter, \(h \to 0\) and \(h V \to \infty\), the joint clock-and-hole law stabilizes, and \(T \le 12 s + 1\) eventually. Let \(G = F_j - F_i\) be the one-step corrector gradient, and let \(\delta\) denote the difference between two cluster points (ultralimits) of bounded local expectations along this joined filter. Five steps prove \(\delta\langle G S \rangle = 0\) for every bounded local one-step test observable \(S\):
\begin{enumerate}
  \item \emph{Start-only harmonicity:} For tests depending only on the starting site, \(\E_i[d + G] = (1 - z)\E_i[F_j]\), which vanishes in \(L^2\) by~\eqref{eq:variational-T}, forcing \(\delta\langle G S \rangle = 0\).
  \item \emph{Hole-to-all extension:} Extending \(F\) from holes to all sites via local representatives incurs an \(L^4\)-controlled error of order \(O_s(\eta^{1/4})\) on events of probability \(\eta\), while a half-field comparison eliminates transverse response on high-exposure exceptional events.
  \item \emph{Sublinear ergodic growth:} By \(\Z^3\)-ergodicity and the \(O_s(\eta^{1/4})\) extension bound, any nonzero box-averaged pairing with \(\delta\) would grow linearly in step count \(n\) while the extension bound grows only as \(O_s(n^{3/4})\), forcing weak sublinear growth of extended increments.
  \item \emph{Local connectivity:} Whenever the one-step exit probability from a nonempty finite hole set \(D \ne \varnothing\) is at most \(\eta\) at every site, \(1 \le (1 - z + \eta)\Tr_D(I - z U)^{-1}\); comparing against the two-port pin diagonal bound guarantees high-probability local connectivity between nearby representatives using continuous edge weights \(p / \max(p, \tau)\) without assuming continuity at threshold \(\tau\).
  \item \emph{Multi-step cancellation:} Summing centered one-step tests over \(n = R^2\) steps, truncating at scale \(j R\) and displacement \(j^2 R\) (with each endpoint connection failure below \(j^{-4}\) and the total truncation loss including excessive displacement bounded by \(C_s / j^4\)), subtracting radius-\(R\) averages at both endpoints, and taking limits in the order \(R \to \infty\) then \(j \to \infty\) yields \(\delta\langle G S \rangle = 0\) for all bounded local one-step observables \(S\).
\end{enumerate}

Decomposing the current in~\eqref{eq:variational-T} across connected hole components and dyadic scales reduces \(\delta(T)\) to localized gradient pairings, forcing \(T\) to have a single cluster point \(K_\infty(1, s)\). Finally, strict positivity \(K_\infty(1, s) > 0\) is proved entirely inside the fixed-temperature core without touching low-temperature expansions: shifting lifted coordinates along \((1, 1, 1)\) changes the extended height \(x_1 + \tilde{F}\) by \(1 + \Delta \tilde{U}\) on locally connected events, whose translation-invariant mean is \(1\), yielding
\begin{equation}\label{eq:positivity-core}
  1 \le C_{s, \eta}\sqrt{2 T} + \eta + C_s \eta^{1/4}.
\end{equation}
Fixing \(\eta > 0\) sufficiently small forces \(K_\infty(1, s) > 0\). Rescaling by \(1/\beta\) for any \(\beta, \tx > 0\) with \(\beta \tx = s\) completes Theorem~\ref{thm:winding}.

\section{Bloch's Magnetization Expansion}\label{sec:bloch-scattering}

Having established spontaneous ferromagnetic order and spin stiffness at fixed temperature, we now send \(s \to \infty\) after the thermodynamic and zero-field limits. This section proves Theorem~\ref{thm:bloch}: we derive explicit \(O(s^{-3})\) asymptotics for the simple cubic heat-kernel return and bond-difference sums (the latter also entering Section~\ref{sec:dyson-expansion}) and compare the interacting magnetization deficit \(\half - m(s)\) with \(n(s)\) from below (\(O(s^{-3})\)) and above (\(O(s^{-43/16})\)).

\subsection{Simple cubic heat-kernel asymptotics}\label{subsec:bloch-heat}

By coordinate reflection symmetry, the three-dimensional continuous-time simple cubic heat kernel~\eqref{eq:heat-def} factorizes into one-dimensional integrals: \(p_t(0) = u(t)^3\) and \(g(t) = p_t(0) - p_t(e_1) = u(t)^2 v(t)\), where
\begin{equation}\label{eq:1d-uv}
  u(t) = \frac{1}{\pi} \int_0^\pi \ee^{-2t(1 - \cos k)}\,\dd k,
  \qquad
  v(t) = \frac{1}{\pi} \int_0^\pi (1 - \cos k)\,\ee^{-2t(1 - \cos k)}\,\dd k.
\end{equation}
Setting \(y = 2\sin(k/2)\) turns the dispersion \(2(1 - \cos k)\) into \(y^2\) exactly. Rather than dividing by the vanishing Jacobian \(\cos(k/2) = \sqrt{1 - y^2/4}\) at \(k = \pi\), we bound the difference between the integrand and its low-order polynomial expansion in \(y\) before changing variables and integrate the remainder against zeroth, second, and fourth Gaussian moments on \([0, \infty)\). Writing \(a(t) = (4\pi t)^{-1/2}\), this gives uniform bounds for all real \(t \ge 1\):
\begin{equation}\label{eq:1d-bounds}
  \left\lvert u(t) - a(t) - \frac{a(t)}{16 t} \right\rvert \le \frac{3}{t^2},
  \qquad
  \left\lvert v(t) - \frac{a(t)}{4 t} \right\rvert \le \frac{3}{t^2}.
\end{equation}
Forming \(u(t)^3\) and \(u(t)^2 v(t)\) and summing over \(t = j s\) (\(j \ge 1\)) via the Dirichlet series \(\zeta(\alpha) = \sum_{j \ge 1} j^{-\alpha}\) (\(\alpha > 1\)) proves absolute convergence of \(n(s)\) and \(\mathcal{B}(s)\) together with explicit \(O(s^{-3})\) remainders for every \(s \ge 1\):
\begin{align}
  \left\lvert n(s) - \frac{Z_{3/2}}{s^{3/2}} - \frac{3 Z_{5/2}}{16\,s^{5/2}} \right\rvert &\le \frac{121\,\zeta(3)}{s^3}, \label{eq:heat-return-exp} \\
  \left\lvert \mathcal{B}(s) - \frac{Z_{5/2}}{4\,s^{5/2}} \right\rvert &\le \frac{81\,\zeta(3)}{s^3}. \label{eq:heat-bond-exp}
\end{align}
Note that the coefficient \(3/16\) in~\eqref{eq:heat-return-exp} arises directly from three orthogonal copies of the one-dimensional lattice-dispersion correction \(1/16\) in~\eqref{eq:1d-bounds}, while the factor \(1/4\) in~\eqref{eq:heat-bond-exp} comes from \(v(t) \sim a(t)/(4t)\).

\subsection{Two-sided Bloch comparison}\label{subsec:bloch-upper}

Write \(d(s) = \half - m(s)\) for the spontaneous magnetization deficit. Comparing \(d(s)\) with the ideal simple cubic return sum \(n(s)\) requires two completely different arguments for the lower and upper bounds. For earlier comparisons of pinned down-spin probabilities with the ideal-magnon return kernel, see~\cite[Secs.~2--3 and~9]{openai2026lattice} and~\cite[Sec.~4]{goel2026heisenberg}; our sharper \(O(s^{-43/16})\) comparison uses the two-sided constructions below.

\paragraph{Lower bound via finite-sum tangent minorants.}
On a finite torus \(\Lambda_L\) with positive seam field \(h > 0\), let \(A = s \sum_{e \in E_L} P_e + h M_z\), and for a real orthonormal eigenmode \(f : \Lambda_L \to \R\) of the discrete Laplacian define the spin-raising operator \(B = \sum_{i \in \Lambda_L} f(i) S_i^+\). For any signed transition energy \(x \in \R\) and any \(y \ge 0\), convexity of the exponential gives the tangent minorant \(\ee^{-j x} \ge \ee^{-j y}[1 + j(y - x)]\) for \(j = 1, \dots, N\); multiplying by \(\ee^x - 1\) and summing over \(j = 1, \dots, N\) yields an upper bound of \(1\) for every \(x \in \R\) (by telescoping when \(x > 0\) and nonnegativity when \(x \le 0\)). Averaging this spectral inequality against the squared matrix elements of \(B\) in an eigenbasis of \(A\) yields the double commutator term \(-p\langle [[A, B], B^\dagger] \rangle\) with positive geometric coefficient \(p = \sum_{j=1}^N j \ee^{-j y}\). By translation averaging and spin-\(1/2\) operator positivity, \(\langle [[A, B], B^\dagger] \rangle \le h \langle [B, B^\dagger] \rangle + s \mathcal{E}(f)\) (where \(\mathcal{E}(f) = \langle f, -\Delta f \rangle\) is the discrete Dirichlet energy of \(f\)), giving the lower bound \(-p\langle [[A, B], B^\dagger] \rangle \ge -p h \langle [B, B^\dagger] \rangle - p s \mathcal{E}(f)\); setting \(y = h + s \mathcal{E}(f)\) cancels the magnetic-field term (which survives even on the constant mode where \(\mathcal{E}(f) = 0\)). Summing \(B^\dagger B\) over a complete real orthonormal basis of Laplacian eigenmodes counts the total number of down spins and relates \(m_L(s, h)\) directly to the finite-\(N\) lattice return sum. Taking limits in the order \(L_n \to \infty\), \(h \downarrow 0\), and \(N \to \infty\), and feeding in the coarse bound~\eqref{eq:spontaneous-coarse} to control the error term, yields
\begin{equation}\label{eq:bloch-lower}
  n(s) - d(s) \le \frac{C_-}{s^3}
\end{equation}
for all sufficiently large \(s\).

\paragraph{Upper bound via two-sided smoothed hole returns.}
In the reverse direction, we sharpen the pinned return-kernel estimate of Section~\ref{subsec:order-spontaneous} in four ways:
\begin{enumerate}
  \item On each exposed-set configuration, low-frequency test fields are extended from the holes to all sites while keeping the leading Dirichlet coefficient equal to \(1\), isolating the excess Dirichlet energy near missing bonds and assigning failed sites to geometric exceptions.
  \item Products over time-varying hole sets are transferred to static single-slice estimates by matrix reflection and Cauchy--Schwarz, simultaneously controlling the squared Hilbert--Schmidt norm and removing step-discretization error at fixed \(L\).
  \item Return lags beyond \(2r + 1\) periods are controlled by placing \(r\) smoothing periods before and after the test point with local averaging radius \(k\), leaving per unit volume a constant mode \(O(1/((1 - z) V))\) (which vanishes as \(L \to \infty\) at fixed \(h > 0\)), a short-range error \(O(1/(s k))\), a normalized squared Hilbert--Schmidt norm \((k^2/(s V))\Tr(U_H^r (U_H^r)^\top)\) on the hole-restricted one-period kernel \(U_H\), and the fraction of bad centers.
  \item Pinning a single site alters the weight only when that site belonged to the original exposed set, bounding the normalization loss at the square of the one-point exposure rate.
\end{enumerate}
With the dyadic temperature scale \(u\) from Section~\ref{subsec:order-spontaneous} (\(s \asymp u^8\)), choosing \(r = u^{20}\) and \(k = u^{14}\) bounds the short-time deficit by \(O(u^{-43/2} \sum_{j \ge 1} j^{-3/2}) = O(s^{-43/16})\) and the long-time trace contribution by \(O((k^2/s) u^{-42}) = O(u^{-22}) = O(s^{-11/4})\). Thus
\begin{equation}\label{eq:bloch-upper}
  d(s) - n(s) \le \frac{C_+}{s^{43/16}}
\end{equation}
holds for all sufficiently large \(s\) (and also in a fixed-positive-field form prior to taking \(h \downarrow 0\), which is reused in Section~\ref{sec:dyson-expansion}). Combining~\eqref{eq:bloch-lower} and~\eqref{eq:bloch-upper} establishes the sharper bound \(\abs{d(s) - n(s)} \le C_1 s^{-43/16}\); since \(43/16 > 66/25\) and \(3 > 66/25\), combining with~\eqref{eq:heat-return-exp} proves Theorem~\ref{thm:bloch}.

\section{Two-Label Scattering on the Punctured Lattice}\label{sec:twotag}

This section proves Theorem~\ref{thm:twotag}, identifying Dyson's simple-cubic scattering constant \(Q\) with the continuous-time axial contact occupation time of two interacting interchange labels on \(\Z^3 \setminus \{0\}\) and certifying both \(Q\) and \(C_{\mathrm{spin}}\) to width \(10^{-20}\) via exact integer recurrences and adjoint rational certificates.

\subsection{Punctured-lattice Green function}\label{subsec:bloch-twotag}

Consider two distinguishable labels at \(a \ne b \in \Z^3\) driven by the common rate-\(1\) nearest-neighbor exchange clocks, and set \(p = a - b \in \Z^3 \setminus \{0\}\). Although each label individually leaves its site at total rate \(6\), whenever \(a\) and \(b\) are adjacent the shared bond between them rings only once. Uniformizing at total rate \(12\) gives the relative-coordinate Markov operator \(P\) on \(\Z^3 \setminus \{0\}\) induced by~\eqref{eq:twotag-step}: for each of the six unit directions \(v\), if \(p + v \ne 0\) the transition moves to \(p + v\) with probability \(2/12\); if \(p + v = 0\), it swaps the labels (\(p \mapsto -p\)) with transition probability \(1/12\) and holds at \(p\) with probability \(1/12\). The origin \(p = 0\) is never visited.

Define the free cubic lattice Green function on \(\Z^3\) by
\begin{equation}\label{eq:free-green}
  M(p) = \left\langle \frac{1}{D(k)} \prod_{r=1}^3 \cos(p_r k_r) \right\rangle,
  \qquad p \in \Z^3.
\end{equation}
Once \(1/D\) is shown integrable on \((0, \pi]^3\) (Section~\ref{subsec:bloch-cert}), dominated convergence from finite-support Fourier powers of \(S(k) = \sum_{r=1}^3 \cos k_r\) proves \(M(p) \to 0\) as \(\norm{p} \to \infty\), and Fourier inversion gives \(H_0 M = 4 \delta_0\) for the free relative generator \(H_0 f(p) = 12 f(p) - 2 \sum_{\norm{v}_1 = 1} f(p + v)\). Set
\begin{equation}\label{eq:punctured-F}
  A(p) = \frac{1}{2}\bigl(M(p + e_1) + M(p - e_1)\bigr),
  \qquad
  F(p) = \frac{A(p) - x M(p)}{2(1 - x)},
\end{equation}
where \(x = \langle (\cos k_1 - \cos k_2)^2 / (2D) \rangle \in (0, 1)\) (also verified in Section~\ref{subsec:bloch-cert}). Direct cosine identities yield \(F(-p) = F(p)\), \(A(e_1) - A(e_2) = x\), \(2(1 - x)(F(e_1) - F(0)) = x\), and \(F(e_2) = F(e_3) = F(0)\). Using the auxiliary value \(F(0)\) solely to eliminate the forbidden jump into the origin, the symmetry \(F(-e_1) = F(e_1)\) cancels the swap transition at \(\pm e_1\) and yields the exact punctured-lattice Poisson equation
\begin{equation}\label{eq:punctured-eq}
  12(I - P) F(p) = \mathbf{1}_{\{\pm e_1\}}(p) \qquad \text{for all } p \in \Z^3 \setminus \{0\},
\end{equation}
avoiding any matrix inversion at the isolated zero mode \(k = 0\). By the discrete maximum principle on \(\Z^3 \setminus \{0\}\), solutions vanishing at infinity are unique and \(F \ge 0\). Independently of time integration, normalization of the Poisson mixture in~\eqref{eq:visit-G-def} immediately yields \(0 \le \mathrm{visit}_t(a, b) \le 1\) for all \(a \ne b\) and \(t \ge 0\). Meanwhile, the finite partial sums \(\frac{1}{12} \sum_{j = 0}^{N-1} (P^j \mathbf{1}_{\{\pm e_1\}})(p)\) increase monotonically, stay bounded above by \(F(p)\), and converge to a solution of~\eqref{eq:punctured-eq} vanishing at infinity, which therefore equals \(F(p)\) identically. Integrating each Poisson weight \(\int_0^\infty \ee^{-12t} (12t)^j / j!\,\dd t = 1/12\) yields integrability of \(\mathrm{visit}_t(e_1, 0) + \mathrm{visit}_t(-e_1, 0)\) on \((0, \infty)\) and
\begin{equation}\label{eq:G-Q-exact}
  G = 2 F(e_1) = \frac{I}{3} + \frac{2x}{3(1 - x)},
  \qquad
  1 + 2G = 1 + \frac{2}{3}I + \frac{4x}{3(1 - x)} = Q,
\end{equation}
proving parts (1) and (2) of Theorem~\ref{thm:twotag}. In terms of the free lattice Green function~\eqref{eq:free-green}, cubic symmetry gives \(M(e_1) = I/3\) and \(M(e_1 + e_2) = (I - x)/3\), so \(x = 3[M(e_1) - M(e_1 + e_2)]\) coincides with Dyson's simple-cubic scattering parameter~\cite{dyson1956a,dyson1956b}; replacing the exact integral \(x \approx 0.185237\) by the crude estimate \(x \approx 1/5\) raises \(Q = 1 + \tfrac{2}{3}I + \tfrac{4x}{3(1-x)}\) from \(1.6473926582\ldots\) to \(1.67759\ldots \approx 1.68\), matching the historical estimate \(Q \simeq 1.68\) obtained from approximate lattice constants in Dyson~\cite{dyson1956b}.

\subsection{Exact recurrences for 20-digit certification}\label{subsec:bloch-cert}

To establish integrability of \(1/D\) and certify \(Q\) and \(C_{\mathrm{spin}}\) to \(20\) decimal places without floating-point arithmetic, set \(S(k) = \cos k_1 + \cos k_2 + \cos k_3\) and define the normalized even moments \(u_n = \langle (S/3)^{2n} \rangle\) (\(n \ge 0\)). Integrating \(\sin k_1\, S^{j+1}\) by parts against the symmetric weights \(1, \cos k_2, \cos k_2 \cos k_3\) and eliminating the three mixed moments yields the exact three-term recurrence for \(u_n\) (established for simple cubic walk returns by Joyce~\cite{joyce2001}):
\begin{equation}\label{eq:u-rec}
  36(n + 1)^3 u_{n+1} = 2(2n + 1)(10n^2 + 10n + 3)\,u_n - n(4n^2 - 1)\,u_{n-1}
  \qquad (n \ge 1),
\end{equation}
with \(u_0 = 1\), \(u_1 = 1/6\), \(u_n \ge 0\), and \(u_{n+1} \le u_n\). Writing \(b(r) = 2(2r + 1)(10r^2 + 10r + 3)\) and \(c(r) = r(4r^2 - 1)\), define the discrete flux and adjoint operator for any weight sequence \(w(r)\):
\begin{align}
  H_w(n) &= 36(n + 1)^3 w(n)\, u_{n+1} - c(n + 1) w(n + 1)\, u_n, \label{eq:flux-def} \\
  (L w)(r) &= 36 r^3 w(r - 1) - b(r) w(r) + c(r + 1) w(r + 1), \label{eq:adj-def}
\end{align}
which obey the exact summation-by-parts identity \(H_w(n) - H_w(n + 1) = (L w)(n + 1)\, u_{n+1}\). Choosing the elementary comparison weight \(w_0(r) = (r + 1)^{-2}\) gives \(H_{w_0}(n) \ge 0\) and \((L w_0)(n + 1) \ge 1\), immediately proving \(\sum_{n \ge 1} u_n \le 6\) and \((n + 1) u_n \to 0\). Pairing consecutive even and odd terms in the almost-everywhere identity \((3 - S)^{-1} = \frac{1}{3} \sum_{n \ge 0} (1 + S/3)(S/3)^{2n}\) (valid everywhere on \((0, \pi]^3\) except the zero-measure corner \((\pi, \pi, \pi)\)) justifies term-by-term integration on \((0, \pi]^3\), proving \(1/D \in L^1((0, \pi]^3)\) together with the exact series representations
\begin{equation}\label{eq:Ix-series}
  I = \sum_{n = 1}^\infty u_n,
  \qquad
  x = \frac{1}{2}\!\left(1 - 3 \sum_{n = 1}^\infty \frac{u_n}{2n - 1}\right).
\end{equation}

For \(20\)-digit certification, the first \(256\) terms (\(n = 1, \dots, 256\)) of both series are scaled by \(36^n\) and verified inside the proof kernel by a \(256\)-row exact integer recurrence certificate. For the two infinite tails (\(n \ge 257\)), we construct explicit polynomials \(P_U(r)\) of degree \(16\) and \(P_V(r)\) of degree \(15\) together with positive integers \(K_U, K_V\) defining rational weights \(w(r) = P(r) / (K \prod_{j=1}^{18} (r + j))\) whose adjoint residuals satisfy
\begin{equation}\label{eq:adj-res}
  0 \le \frac{1}{f(r)} - (L w)(r) \le 3 \times 10^{-23}
  \qquad \text{for all real } r \ge 256,
\end{equation}
with \(f(r) = 1\) for \(I\) and \(f(r) = 2r - 1\) for \(\sum u_n / (2n - 1)\), verified algebraically on \(r = 256 + y\) (\(y \ge 0\)). By summation by parts and \(\sum_{n \ge 1} u_n \le 6\), adding \(H_w(256)\) to each \(256\)-term partial sum encloses the full infinite sum within an upper margin of \(6 \times 3 \times 10^{-23} = 1.8 \times 10^{-22}\).

For \(\zeta(5/2) = \sum_{j = 1}^\infty j^{-5/2}\), the first \(35\) terms are enclosed by kernel-checked integer square witnesses \(a_j^2 j^5 \le 10^{52} \le (a_j + 1)^2 j^5\), while the infinite tail \(\sum_{j \ge 36} j^{-5/2}\) is bracketed by telescoping explicit Euler--Maclaurin antiderivatives \(F_\pm(r) = P_\pm(r) / (r^{13} \sqrt{r})\) on \(r \ge 36\), where
\begin{equation}\label{eq:zeta-poly}
  P_+(r) = \frac{2}{3} r^{12} + \frac{1}{2} r^{11} + \frac{5}{24} r^{10}
         - \frac{7}{128} r^8 + \frac{143}{3072} r^6
         - \frac{2431}{32768} r^4 + \frac{146965}{786432} r^2,
\end{equation}
\(P_-(r) = P_+(r) - 25667195 / 37748736\), and the telescoping inequalities \(F_-(r) - F_-(r + 1) \le r^{-5/2} \le F_+(r) - F_+(r + 1)\) follow from the opposite polynomial signs \(E_-(r) \le 0 \le E_+(r)\) of \(E_\pm(r) = (P_\pm(r) - r^{11})^2 (r + 1)^{27} - P_\pm(r + 1)^2 r^{27}\) on \(r = 36 + y\) (\(y \ge 0\)). Combining with \(20\)-digit bounds on \(\pi\) yields all five exact rational enclosures recorded in Table~\ref{tab:cert}, completing Theorem~\ref{thm:twotag}.

\begin{table}[t]
\centering
\caption{Certified exact decimal enclosures proved inside Lean~4.36.0 with zero floating-point arithmetic. The enclosures for \(Q\) and \(C_{\mathrm{spin}}\) appear directly in Theorem~\ref{thm:twotag}(3); the intermediate bounds for \(I\), \(x\), and \(\zeta(5/2)\) are kernel-checked prerequisites.}
\label{tab:cert}
\footnotesize
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Certified lower bound & Certified upper bound \\
\midrule
Watson integral \(I = 3\langle D^{-1} \rangle - 1\) & \(0.51638605915197801815601\) & \(0.51638605915197801815620\) \\
Anisotropy integral \(x = \langle (\cos k_1 - \cos k_2)^2 / (2D) \rangle\) & \(0.18523745702555411605646\) & \(0.18523745702555411605675\) \\
Riemann zeta value \(\zeta(5/2)\) & \(1.34148725725091717975\) & \(1.34148725725091717976\) \\
Two-magnon scattering constant \(Q = 1 + 2G\) & \(1.64739265821251824292\) & \(1.64739265821251824293\) \\
Stiffness coefficient \(C_{\mathrm{spin}} = -2(\tfrac{3}{16} + \tfrac{Q}{4}) Z_{5/2}\) & \(-0.03609781634012143635\) & \(-0.03609781634012143634\) \\
\bottomrule
\end{tabular}
\end{table}

\section{Asymptotic Expansion of the Spin Stiffness}\label{sec:dyson-expansion}

This section proves Theorem~\ref{thm:dyson}. Working at fixed positive seam field \(h \in (0, 1/2]\) on a single-bond discrete-time approximation to the refreshed transverse response, we decompose the stiffness into three transparent physical pieces: the exposed-site density, the one-period excess squared displacement of holes, and the all-lag corrector pairing. Evaluating the excess squared displacement via half-period cofactors reduces it to a prior two-tag covariance governed by the punctured-lattice constant \(Q\) of Theorem~\ref{thm:twotag}, while dyadic multiscale current bounds suppress the all-lag corrector pairing uniformly in \(h\). Taking limits in the strict order \(\Delta \downarrow 0\), \(L_n \to \infty\), \(h \downarrow 0\), and finally \(s \to \infty\) produces all four asymptotic identities~\eqref{eq:thm7-gas}--\eqref{eq:thm7-full} with absolute remainder at most \(s^{-13/5}\).

\subsection{Refreshed finite-mesh stiffness balance}\label{subsec:dyson-balance}

For quantitative stiffness asymptotics, discretize the exchange period \([0, s]\) into \(2n\) equal time steps of width \(\Delta\) with \(n > 0\) even and \(n \Delta = s / 2\) (requiring \(L \ge 3\), \(3 L^3 \Delta \le 1\), and \(24 \Delta \le 1\)), where at most one bond of \(E_L\) rings in each step, each with probability \(\Delta\). Every finite-mesh asymptotic estimate below is quantified in the strict order: all sufficiently large \(s\), each fixed \(h \in (0, 1/2]\), all sufficiently large even \(L = L(s, h)\), and all sufficiently fine admissible meshes \(\Delta\) (i.e., sufficiently large even \(n\)). Because every single-bond transposition differs from the identity by rank at most \(1\), the local determinant error is \(O_{L, s, h}(\Delta^2)\) per step; averaging against exponential mark-count moments proves that the discrete-mesh refreshed transverse functional \(\mathcal{T}_{L, s, h, \Delta}\) converges directly to the physical transverse response \(R_y(L, 1, s; h L^3)\) as \(\Delta \downarrow 0\) at fixed \((L, s, h)\).

Let \(\nu\) denote the expected exposed-site density on the mesh, let \(D_{\mathrm{full}}\) denote the volume-averaged excess one-period squared displacement of holes beyond the ideal diffusive value \(2s\) per hole, let \(b^{\mathrm{r}}\) denote the expected one-period displacement read in reverse time, and let \(v = (I - z U)^{-1} b\) solve the discounted corrector equation on the extended one-period kernel \(U\) (\(z = \ee^{-h}\)). Rearranging the refreshed quadratic representation yields the exact finite-mesh stiffness balance
\begin{equation}\label{eq:stiff-balance}
  \mathcal{T}_{L, s, h, \Delta}
  = 2s(1 - \nu) + D_{\mathrm{full}} - 2z \langle b^{\mathrm{r}}, v \rangle.
\end{equation}
The minus sign on the last term reflects the opposite orientation of backward and forward displacements at the arrival slice. The target approximation is \(2s(1 - 2 n_s(z) - 2 Q \mathcal{B}_s(z))\), where \(n_s(z) = \sum_{r \ge 1} z^r p_{r s}(0)\) and \(\mathcal{B}_s(z) = \sum_{r \ge 1} z^r g(r s)\) are the positive-field return and bond-difference sums. First, the positive-field Bloch comparison (Section~\ref{subsec:bloch-upper}) controls the exposed-site density under the same ordered quantifiers:
\begin{equation}\label{eq:nu-bound}
  \abs{\nu - 2 n_s(z)} \le C_1 s^{-66/25}.
\end{equation}

\subsection{Half-period two-label covariance}\label{subsec:dyson-twotag}

To isolate the Dyson two-magnon term inside \(D_{\mathrm{full}}\), condition on the half-period exchange record of a single distinguished tag and expand the remaining network by cofactors. The weight of an exposed leg converts into twice the product of the corresponding unexposed leg weight and the diagonal of the return resolvent minus the identity, with discretization error vanishing at fixed \((L, s, h)\). Truncating the return series at \(J_s = \lceil s^4 \rceil\) periods and controlling accumulated inflows via auxiliary inflow-counting variables produces a one-sided \(O(s^{-9/4})\) deficit bound; because total mass is already matched by~\eqref{eq:nu-bound}, this upgrades immediately to a two-sided comparison for bounded signed observables depending on the half-period displacement \(D_i\), pairing them with the post-half-period return kernel \(\sum_{r=1}^{J_s} z^r p_{r s - s/2}(D_i)\).

Adding a single bond step at the end of a half-period changes the squared displacement by \(w^2 - 2 w b_-(x)\), where \(w \in \{-1, 0, 1\}\) is the bond's axis-\(0\) increment and \(b_-(x)\) is the backward-averaged displacement to the start of the half-period. Subtracting the step mean splits the excess variance into a single-exposed-leg sum, multi-leg residuals (controlled exponentially via \(\ee^{u - u^2} \le 1 + u + u^2\) and Palm-type cross-section measures conditioned on a specified bond mark), and vanishing discretization terms. Truncating the single-leg sum at the diffusive scale and transferring to the prior clock law expresses the half-period excess via the prior two-tag covariance
\begin{equation}\label{eq:PJ-def}
  P_J = \frac{1}{V} \sum_{i \in \Lambda_L} \E_{\mathrm{prior}}\!\left[
    \left(\sum_{j \ne i} \bigl(D_{j, 1}^2 - s\bigr)\right)
    \sum_{r = 1}^{J} z^r p_{r s - s/2}(D_i)
  \right],
\end{equation}
centered by the ideal half-period variance \(s\) of a single tag. Linking the two half-periods introduces a mid-period crossing product between pre-cut and post-cut conditional drifts, whose space-and-clock expectation is bounded in absolute value by \(s^{-161/100}\), while the half-period transfer error is at most \(s^{-33/20}\) (both under the ordered quantifiers above). Summing both half-periods (factor \(2\)) and the cofactor multiplicity (factor \(2\)) gives
\begin{equation}\label{eq:Dfull-PJ}
  \abs{D_{\mathrm{full}} - 4 P_{J_s}} \le 2 s^{-33/20} + 2 s^{-161/100}.
\end{equation}

The prior covariance \(P_J\) vanishes identically if the two tags \(i \ne j\) moved independently; a nonzero value arises from shared-bond encounters where \(i\) and \(j\) occupy adjacent sites at the moment their common bond rings, together with a finite-mesh discretization correction proportional to \(4 \Delta^2 D(k)\) that vanishes as \(\Delta \downarrow 0\). Pairing the one-step change of a cosine mode with the centered squared-displacement change and reading the exchange word backward up to the contact step produces the axial factor \(1 - \cos k_1\) (generating the bond-difference kernel \(g(rs)\)) multiplied by the remaining two-tag axial contact integral. Bounding the remaining expected discrete-time occupation time beyond \(t = n \Delta \ge 1\) by \(3000 / \sqrt{t}\) (via domination by twice the free cubic Green function) and cutting the contact integral between \(s^{1/4}\) and \(2 s^{1/4}\) yields the leading coefficient \(-(1 + 2G) = -Q\) for each period \(r\), with infinite-lattice remainder at most \(10^8 r^{-2} s^{-13/8}\) per period alongside the mesh-discretization and finite-torus boundary terms. On the finite torus \(\Lambda_L\), comparing the lifted two-tag walk with the infinite-lattice walk yields, for all \(s \ge 256\), \(z \in [0, 1]\), \(J \in \Nat\), and admissible meshes,
\begin{equation}\label{eq:PJ-Q}
  \left\lvert P_J + s Q \sum_{r = 1}^J z^r g(r s) \right\rvert
  \le C_2 s^{-13/8} + J\,\eta(L, s, \Delta),
\end{equation}
where the mesh-dependent part of \(\eta(L, s, \Delta)\) vanishes as \(\Delta \downarrow 0\) at fixed \((L, s)\) and its residual part \((s/2) \cdot 128\,\ee^{60s}/L\) vanishes as \(L \to \infty\) at fixed \((s, J)\).

\subsection{Multiscale lag-current bounds}\label{subsec:dyson-lag}

It remains to bound the all-lag corrector pairing \(\langle b^{\mathrm{r}}, v \rangle\) in~\eqref{eq:stiff-balance} uniformly in \(h \in (0, 1/2]\). Define the Dirichlet quadratic form \(D_z(f) = \langle f, (I - z U) f \rangle\), which satisfies \(D_z(f) \ge (1 - z) \langle f^2 \rangle\) at fixed \(h > 0\). To avoid summing absolute values over \(O(h^{-1})\) periods, we estimate \(\langle f, U b \rangle\) in the dual norm \(\sqrt{D_z(f)}\) through four spatial-renormalization steps:
\begin{enumerate}
  \item Extending a hole-supported test function across exposed sites keeps the residual as a signed sum canceled against island-interior return potentials.
  \item Diffusive-scale smoothing replaces the arrival row of \(U\) by a local neighborhood average, and shifting the time cut pairs the smoothed test with spatially averaged currents.
  \item Starting from a box of diffusive side \(N \asymp s^{1/2}\) and doubling box sides \(M\) up to \(L\), the pairing of volume-normalized currents with first differences scales with exponent \(-3/4\), while three-dimensional box shifts contribute \(M / M^{3/2} = M^{-1/2}\), which is geometrically summable across dyadic scales and leaves a final \(O_s(1/L)\) global remainder.
  \item Removing amplitude cutoffs by truncation and rescaling, and applying the same estimate in reversed time, gives for all sufficiently large \(s\), every \(h \in (0, 1/2]\), all sufficiently large even \(L\), and sufficiently fine \(\Delta\):
  \begin{equation}\label{eq:dual-Ub}
    \abs{\langle f, U b \rangle} \le 2 s^{-19/20} \sqrt{D_z(f)},
    \qquad
    \abs{\langle f, U^\top b^{\mathrm{r}} \rangle} \le 2 s^{-19/20} \sqrt{D_z(f)}.
  \end{equation}
\end{enumerate}
Writing \(v = b + z w\) with \(w = U v\), we have \((I - z U) w = U b\), so~\eqref{eq:dual-Ub} implies \(\sqrt{D_z(w)} \le 2 s^{-19/20}\). Substituting into \(\langle b^{\mathrm{r}}, w \rangle = \langle b, U^\top b^{\mathrm{r}} \rangle + z \langle w, U^\top b^{\mathrm{r}} \rangle\) together with \(\sqrt{D_z(b)}\) of exponent \(-3/4\) bounds \(\abs{\langle b^{\mathrm{r}}, w \rangle} \le s^{-33/20}\), while the zero-lag term \(\langle b^{\mathrm{r}}, b \rangle\) is bounded by the mid-period crossing estimate \(s^{-161/100}\). Hence, uniformly in \(h \in (0, 1/2]\) (under the same ordered quantifiers in \(s, h, L, \Delta\)),
\begin{equation}\label{eq:lag-bound}
  \abs{\langle b^{\mathrm{r}}, v \rangle} \le s^{-161/100} + s^{-33/20}.
\end{equation}

Combining the stiffness balance~\eqref{eq:stiff-balance} with the density bound~\eqref{eq:nu-bound}, the half-period transfer~\eqref{eq:Dfull-PJ}, the two-tag covariance~\eqref{eq:PJ-Q}, the lag bound~\eqref{eq:lag-bound}, and the truncation tail \(\sum_{r > J_s} z^r g(rs) \le C_3 s^{-3}\) yields the complete finite-mesh error bound recorded in Table~\ref{tab:budget}:
\begin{equation}\label{eq:mesh-total}
  \left\lvert \mathcal{T}_{L, s, h, \Delta} - 2s\bigl(1 - 2 n_s(z) - 2 Q \mathcal{B}_s(z)\bigr) \right\rvert
  \le \mathcal{B}_{\mathrm{err}}(s) + 4 J_s\,\eta(L, s, \Delta),
\end{equation}
where
\begin{equation}\label{eq:err-budget-def}
  \mathcal{B}_{\mathrm{err}}(s)
  = 2 C_1 s^{-41/25} + 4(s^{-33/20} + s^{-161/100}) + 4 C_2 s^{-13/8} + 4 C_3 Q s^{-2}.
\end{equation}

\begin{table}[t]
\centering
\caption{Decomposition of the finite-mesh stiffness error \(\mathcal{B}_{\mathrm{err}}(s)\) in~\eqref{eq:err-budget-def} and the resulting normalized inverse power of \(s\) after dividing by \(2s\). Every normalized exponent strictly exceeds \(13/5 = 2.60\), enabling the unit-prefactor error bound \(\le s^{-13/5}\) in Theorem~\ref{thm:dyson}.}
\label{tab:budget}
\footnotesize
\begin{tabular}{@{}lcc@{}}
\toprule
Error source & Term in \(\mathcal{B}_{\mathrm{err}}(s)\) & Normalized exponent in \(K_\infty/(2\tx)\) \\
\midrule
Exposed-site density vs.\ return sum \(2 n_s(z)\) & \(2 C_1 s \cdot s^{-66/25}\) & \(66/25 = 2.64\) \\
Half-period transfer, crossing, and all-lag pairing & \(4(s^{-33/20} + s^{-161/100})\) & \(53/20 = 2.65\) and \(261/100 = 2.61\) \\
Two-tag covariance and axial contact truncation & \(4 C_2 s^{-13/8}\) & \(21/8 = 2.625\) \\
Bond-difference tail beyond \(J_s = \lceil s^4 \rceil\) & \(4 C_3 Q s \cdot s^{-3}\) & \(3.00\) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Ordered limits isolating \(Q\)}\label{subsec:dyson-ordered}

Taking limits in~\eqref{eq:mesh-total} in the strict order \(\Delta \downarrow 0\) at fixed \((L, s, h)\), then \(L_n \to \infty\) at fixed \((s, h)\) (which eliminates \(4 J_s\,\eta(L_n, s, \Delta)\)), and finally \(h \downarrow 0\) (using Theorem~\ref{thm:winding} for \(\Upsilon_{\mathrm{tr}}(1, s, h) \to K_\infty(1, s)\) and dominated convergence for \(n_s(\ee^{-h}) \to n(s)\) and \(\mathcal{B}_s(\ee^{-h}) \to \mathcal{B}(s)\)) gives
\begin{equation}\label{eq:stiff-ordered-bound}
  \left\lvert \frac{K_\infty(1, s)}{2s} - \bigl(1 - 2 n(s) - 2 Q \mathcal{B}(s)\bigr) \right\rvert
  \le \frac{\mathcal{B}_{\mathrm{err}}(s)}{2s}.
\end{equation}
Every term in \(\mathcal{B}_{\mathrm{err}}(s) / (2s)\) has inverse power strictly larger than \(13/5 = 2.60\), the slowest being \(261/100 = 2.61\) (Figure~\ref{fig:limits}(b) and Table~\ref{tab:budget}). Crucially, we retain this strict \(s^{-261/100}\) exponent margin while forming all linear combinations with Theorem~\ref{thm:bloch} (\(O(s^{-66/25})\)) and~\eqref{eq:heat-return-exp}--\eqref{eq:heat-bond-exp} (\(O(s^{-3})\)), so that each of the four resulting remainders still decays at rate strictly faster than \(s^{-13/5}\) and is therefore bounded by \(s^{-13/5}\) with unit prefactor for all sufficiently large \(s\).

Since \(K_\infty(\beta, \tx) / (2\tx) = K_\infty(1, s) / (2s)\) depends only on \(s = \beta\tx\), the threshold in \(s\) is completely independent of how \(s\) is factored into \(\beta > 0\) and \(\tx > 0\). Combining these bounds establishes~\eqref{eq:thm7-gas}--\eqref{eq:thm7-full}, with~\eqref{eq:thm7-iso} directly isolating \(Q\) as
\begin{equation}\label{eq:Q-extract}
  \left\lvert \frac{s^{5/2}}{Z_{5/2}}
    \left(2 - \frac{K_\infty(\beta, \tx)}{\tx} - 4\!\left(\frac{1}{2} - m(s)\right)\right) - Q \right\rvert
  \le \frac{s^{-1/10}}{Z_{5/2}},
\end{equation}
and \(C_{\mathrm{spin}} = -2(\tfrac{3}{16} + \tfrac{Q}{4}) Z_{5/2}\), completing Theorem~\ref{thm:dyson}.

\needspace{12\baselineskip}
\section{Discussion}\label{sec:discussion}

\subsection{Hydrodynamic spin-wave softening}\label{subsec:disc-hydro}

In the hydrodynamic theory of isotropic ferromagnets~\cite{hh1969}, long-wavelength transverse spin waves have dispersion \(\omega(k) \approx D_{\mathrm{sw}}(T) \abs{k}^2\) controlled by the ratio of the transverse spin stiffness \(\rho_s(T)\) to the spontaneous magnetization \(m(T)\). In our Pauli-twist normalization (\(\rho_s = K_\infty / 4\), \(J_{\mathrm{ex}} = 2\tx\), \(\rho_s(0) = \tx/2\), and \(m(0) = 1/2\)), the zero-temperature spin-wave stiffness is \(D_{\mathrm{sw}}(0) = \rho_s(0)/m(0) = \tx\) (matching the long-wavelength single-magnon energy \(2\tx D(k) = \tx\abs{k}^2 + O(\abs{k}^4)\)), and the normalized hydrodynamic ratio is
\begin{equation}\label{eq:hydro-ratio}
  \frac{D_{\mathrm{sw}}(s)}{D_{\mathrm{sw}}(\infty)}
  = \frac{K_\infty(\beta, \tx) / (2\tx)}{2 m(s)}.
\end{equation}
Under this hydrodynamic identification (which interprets the static thermodynamic ratio~\eqref{eq:hydro-ratio} in terms of dynamical magnon dispersion rather than proving real-time dynamics separately), combining Theorems~\ref{thm:bloch} and~\ref{thm:dyson} yields a rigorous thermodynamic counterpart of the Dyson--Wallace \(T^{5/2}\) law for spin-wave stiffness softening~\cite{dyson1956b,wallace1967}: because \(2m(s) = 1 - 2 Z_{3/2} s^{-3/2} + O(s^{-5/2})\) and \(K_\infty/(2\tx) = 2m(s) - \tfrac{1}{2} Q Z_{5/2} s^{-5/2} + O(s^{-13/5})\), the Bloch \(s^{-3/2}\) term and the lattice-dispersion \(s^{-5/2}\) term both cancel identically in the ratio~\eqref{eq:hydro-ratio}, leaving
\begin{equation}\label{eq:hydro-softening}
  \frac{D_{\mathrm{sw}}(s)}{D_{\mathrm{sw}}(\infty)}
  = 1 - \frac{Q\,Z_{5/2}}{2\,s^{5/2}} + O(s^{-13/5}).
\end{equation}
Thus the leading \(T^{3/2}\) drop of the spin stiffness \(K_\infty\) tracks the magnetization \(m(s)\), while the first genuine interaction renormalization of the ratio~\eqref{eq:hydro-ratio} enters at order \(T^{5/2}\) with a negative sign (\(C_{\mathrm{scat}} = -Q Z_{5/2}/2 < 0\)) enhanced by \(+64.74\%\) above the first-Born approximation (\(Q = 1\)) due to repeated two-magnon rescattering (\(2G = \tfrac{2}{3}I + \tfrac{4x}{3(1-x)} \approx 0.64739\)).

From the microscopic random-interchange proof of Sections~\ref{sec:bloch-scattering}--\ref{sec:dyson-expansion}, this contrast has a clear structural origin. In the spontaneous magnetization, \(1 - 2m(s)\) tracks the noninteracting simple cubic return sum \(2n(s)\) through order \(s^{-5/2}\) (heuris\-tically, two-tag encounters do not alter the leading count of finite-cycle sites until higher order). In the spin stiffness, by contrast, evaluating the excess one-period squared displacement \(D_{\mathrm{full}} \approx 4 P_{J_s}\) via the prior-weighted half-period two-tag covariance~\eqref{eq:PJ-def} and dividing by \(2s\) produces the explicit negative scattering term \(-2 Q \mathcal{B}(s) \sim -\tfrac{1}{2} Q Z_{5/2} s^{-5/2}\) governed by shared-bond encounters between two distinguishable labels.

\subsection{Experimental and numerical probes}\label{subsec:disc-exp}

Two-magnon \(T^{5/2}\) stiffness renormalization has a long experimental history in nearly isotropic three-dimensional Heisenberg ferromagnets such as europium oxide (\(\mathrm{EuO}\)) and europium sulfide (\(\mathrm{EuS}\)): inelastic neutron scattering has mapped the spin-wave spectra of \(\mathrm{EuO}\) and \(\mathrm{EuS}\) across the Brillouin zone~\cite{pda1976} and investigated the temperature-dependent renormalization of the dispersion in \(\mathrm{EuO}\)~\cite{dap1976}, whose long-wavelength quadratic coefficient accesses \(D_{\mathrm{sw}}(T)\). In one-dimensional optical lattices, single-site-resolved imaging has directly observed mobile spin impurities and two-magnon bound states~\cite{fukuhara2013a,fukuhara2013b}, while tunable XXZ chains have enabled measurements of spin-helix relaxation~\cite{jepsen2020}; extending such precision transport and thermodynamic probes to three-dimensional isotropic ferromagnets offers a complementary platform for testing spin-wave interactions.

For quantum Monte Carlo simulations of the three-dimensional spin-\(1/2\) Heisenberg ferromagnet, Theorem~\ref{thm:dyson} provides a sharp zero-parameter benchmark: rather than attempting to extract the small \(s^{-5/2}\) lattice correction separately from magnetization or stiffness curves, forming the linear combination
\begin{equation}\label{eq:qmc-bench}
  \frac{s^{5/2}}{Z_{5/2}}
  \left(2 - \frac{K_\infty(\beta, \tx)}{\tx} - 4\!\left(\frac{1}{2} - m(s)\right)\right)
  \longrightarrow Q = 1.64739265821251824292\ldots
\end{equation}
cancels both the leading \(s^{-3/2}\) Bloch term and the \(s^{-5/2}\) lattice-dispersion term simultaneously. Similarly, Theorem~\ref{thm:winding} gives a rigorous fixed-positive-temperature proof in the three-dimensional ferromagnet of the exact factor-\(3/2\) relation between the thermodynamic zero-field winding limit \(\lim_n A_{L_n} = \tfrac{2}{3} K_\infty\) and the ordered transverse limit \(\lim_{h \downarrow 0} \lim_n R_y(L_n, \beta, \tx; h L_n^3) = K_\infty\) (whereas at any fixed finite volume \(R_y(0) = A_L\)), paralleling the \(SU(2)\) rotational-averaging factor used in ground-state quantum Monte Carlo winding estimators~\cite{sandvik1997}.

\subsection{Open problems}\label{subsec:disc-open}

Several natural questions remain open beyond the scope of Theorems~\ref{thm:exchange}--\ref{thm:dyson}:
\begin{enumerate}
  \item \emph{Macroscopic cycle-length distribution:} proving that the ordered macroscopic cycle lengths of the two-color interchange law \(\mu_{L, s}\) converge to a Poisson--Dirichlet distribution of parameter \(\theta = 2\) (as conjectured in~\cite{guw2011}), together with single-integer and equal-length pair asymptotics.
  \item \emph{Dyson's \(T^4\) magnetization term:} pushing the magnetization comparison past order \(s^{-5/2}\) (and the noninteracting \(s^{-7/2}\) dispersion term) to resolve Dyson's dynamical two-magnon interaction coefficient at order \(s^{-4}\)~\cite{dyson1956b}.
  \item \emph{Quantitative Curie threshold and general spin \(S\):} obtaining an explicit numerical lower bound on the low-temperature threshold \(s_0\) (and comparing against the critical temperature \(s_c\)), extending the spin-stiffness and two-tag scattering analysis to higher spin \(S > 1/2\) (beyond the higher-spin magnetization and free-energy results of~\cite{openai2026spontaneous,openai2026spherical,openai2026bloch,openai2026lattice,goel2026heisenberg}), and determining the critical threshold and full macroscopic cycle-length distribution for the uncolored (\(M = 1\)) random-interchange process on \(\Z^3\).
\end{enumerate}

\appendix
\section{Formal Verification in Lean~4}\label{app:verification}

All seven main theorems stated in Section~\ref{sec:model}, together with the certified rational enclosures in Table~\ref{tab:cert} and all intermediate propositions in Sections~\ref{sec:order}--\ref{sec:dyson-expansion}, have been formally proved from first principles in Lean~4.36.0 using Mathlib~v4.36.0~\cite{lean4,mathlib}. The standalone Apache-2.0 repository is publicly available at \url{https://github.com/takkyu2/heisenberg-dyson-lean} (commit \code{98ab342}; Zenodo Concept DOI: \url{https://doi.org/10.5281/zenodo.25695973}, v1.0.0 DOI: \url{https://doi.org/10.5281/zenodo.25695974}).

\subsection{Dual-kernel comparator verification}\label{subsec:app-verify}

The formalization separates specification and proof strictly according to the Lake Comparator architecture. The independent specification file \code{Challenge.lean} (298 physical lines, 16,390 bytes) imports only \code{Mathlib}, defines all finite-volume operators, interchange laws, thermodynamic limits, heat-kernel sums, and scattering integrals directly, and declares a single \code{private axiom question} whose seven projections supply the seven target theorem signatures in the \code{Heisenberg} namespace. The proof entry point \code{Solution.lean} never imports \code{Challenge.lean}; instead, it proves all seven targets from the 1,290 modules under \code{Dyson/} and bridges all internal definitions to the Mathlib-only specification module \code{Dyson/Statement.lean} via \code{Dyson/Agreement/}.

Every Lean file in the standalone checkout (1,293 \code{module} files totaling 117,547 physical lines, with largest file \nolinkurl{Dyson/Scattering/Rows.lean} at 1,802 lines; total checkout 1,321 files and 5,405,273 bytes, or 5.15~MiB, well below the 500~MiB limit) contains zero \code{sorry} and zero \code{native_decide}. On 2026-12-27~UTC on a Linux x86-64 host (Lean~4.36.0 commit \nolinkurl{611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9}, Mathlib commit \nolinkurl{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}), the complete verification run established:
\begin{itemize}
  \item \emph{Clean build and certificate check:} all 1,292 buildable modules compiled cleanly (20,835 Lake jobs) and passed the 11-wave disjoint build verification (21 Lake jobs, 59.21~s wave check with zero unreachable modules and all 1,292 \code{.olean} artifacts unchanged across waves). The deterministic generator \code{scripts/moments.py --check} matched \code{CertU.lean}, \code{CertV.lean}, and \code{Rows.lean} byte-for-byte; no Lean proof reads Python output.
  \item \emph{Axiom audit:} \code{Audit.lean} verified via \texttt{\#print axioms} that all 7 main theorems and 31 intermediate theorems in the proof graph (\code{Solution.lean} and \code{Dyson/}, independent of the private specification axiom in \code{Challenge.lean}) depend solely on Lean's three standard axioms (\code{propext}, \code{Classical.choice}, \code{Quot.sound}).
  \item \emph{Dual-kernel Comparator acceptance:} inside \code{bubblewrap}~0.12.0, Lake Comparator (285.31~s total; end-to-end \code{scripts/verify.sh} 346.96~s, peak sampled process-tree PSS 7.49~GiB, single-process max RSS 3.67~GiB) confirmed exact type and definition agreement across all seven targets and accepted the solution under both \code{con-ron --jobs=2 --verified} (91,223 exported declarations accepted in \(\approx 21\)~s) and Lean~4.36.0's default kernel (\(\approx 3\)~min), keeping \code{comparator.json} free of \code{external_kernels}.
  \item \emph{Standalone repository integrity:} verification ran directly on the exact standalone source tree (\code{Source SHA256} prefix \code{4f8e89c6}, raw Lean digest prefix \code{7c2c49c2} across 1,293 \code{.lean} files), with offline \code{scripts/check.py sources}, \code{scripts/moments.py --check}, and \code{docs/verification/SHA256SUMS} all passing cleanly.
\end{itemize}

\subsection{Theorem concordance}\label{subsec:app-concordance}

Table~\ref{tab:concordance} maps every main theorem, intermediate proposition, and certified enclosure in this paper to its exact Lean declaration in \code{Challenge.lean}, \code{Solution.lean}, and \code{Dyson/}. Table~\ref{tab:modules} summarizes the architectural grouping of all 1,293 \code{.lean} modules, including the self-contained 809-module fixed-temperature core \code{Dyson.Core}.

\begin{table}[htbp]
\centering
\caption{One-to-one concordance between results in this paper and formally verified Lean~4.36.0 declarations in \code{heisenberg-dyson-lean}. All 7 public targets in \code{Heisenberg} are verified by both Lean's default kernel and \code{con-ron}; entries marked with \(\dagger\) lie in the transitive proof closure of the 7 audited targets, while all other listed declarations are individually audited via \texttt{\#print axioms} in \code{Audit.lean}.}
\label{tab:concordance}
\scriptsize
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}p{4.75cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Paper result & Lean declaration & Proof module \\
\midrule
Theorem~\ref{thm:exchange} & \code{Heisenberg.exchange_clocks} & \code{Solution.lean}, \nolinkurl{Dyson/Agreement/Exchange.lean} \\
Theorem~\ref{thm:order} & \code{Heisenberg.spontaneous_order} & \code{Solution.lean}, \nolinkurl{Dyson/Agreement/Order.lean} \\
Theorem~\ref{thm:clocks} & \code{Heisenberg.stationary_clocks} & \code{Solution.lean}, \nolinkurl{Dyson/Agreement/Process.lean} \\
Theorem~\ref{thm:winding} & \code{Heisenberg.winding_limit} & \code{Solution.lean}, \nolinkurl{Dyson/Agreement/Winding.lean} \\
Theorem~\ref{thm:bloch} & \code{Heisenberg.bloch_law} & \code{Solution.lean}, \nolinkurl{Dyson/Agreement/Series.lean} \\
Theorem~\ref{thm:twotag} & \code{Heisenberg.two_tag_scattering} & \code{Solution.lean}, \nolinkurl{Dyson/Agreement/Series.lean} \\
Theorem~\ref{thm:dyson} & \code{Heisenberg.dyson_stiffness} & \code{Solution.lean}, \nolinkurl{Dyson/Agreement/Series.lean} \\
\midrule
Eq.~\eqref{eq:det-clock}, two-port resolvent & \code{Dyson.Core.Network.det_clock}, \code{pin_pair} & \nolinkurl{Dyson/Core/DetClock.lean}, \nolinkurl{PairPins.lean} \\
Proposition~\ref{prop:spontaneous} & \code{Dyson.Core.Dilute.spontaneous}\(^\dagger\), \code{Cold.ordered}\(^\dagger\) & \nolinkurl{Dyson/Core/Dilute/Positive.lean} \\
Box tails~\eqref{eq:thm2-box-all}--\eqref{eq:thm2-box-eps} & \code{Dyson.Core.MeasureSpin.F}, \code{Concentrates.FM_s} & \nolinkurl{Dyson/Core/MeasureSpin/Concentration.lean} \\
Long-cycle tails~\eqref{eq:thm2-mass-lo}--\eqref{eq:thm2-mass-hi} & \code{Dyson.Core.Mass.H} & \nolinkurl{Dyson/Core/Mass/Tail.lean} \\
Fixed-\(s\) core bundle & \code{Dyson.Core.bulk} & \nolinkurl{Dyson/Core.lean} \\
Stationary measure, density \(2m\) & \code{Dyson.Core.Process.unique}, \code{OrbitLaw.C8} & \nolinkurl{Dyson/Core/Process/Cylinders.lean}, \nolinkurl{OrbitLaw/Holes.lean} \\
Corrector uniqueness, \(K_\infty > 0\) & \code{Dyson.Core.Escape.K8}, \code{Conduct.winding} & \nolinkurl{Dyson/Core/Escape/Identification.lean}, \nolinkurl{Conduct/Positive.lean} \\
Sharp Bloch \(43/16\), \eqref{eq:thm5-return}--\eqref{eq:thm5-bloch} & \code{Dyson.Bloch.D1_strong}, \code{D1}, \code{D2} & \nolinkurl{Dyson/Bloch/Magnet.lean} \\
Two-tag identity~\eqref{eq:G-Q-exact} & \code{Dyson.Cubic.Gstar_formula}, \code{Q_twoTag} & \nolinkurl{Dyson/Scattering/TwoTag.lean} \\
Table~\ref{tab:cert} enclosures & \code{I_interval}, \code{x_interval}, \code{Q_interval}, \code{zeta_interval}\(^\dagger\), \code{spin_interval} & \nolinkurl{Dyson/Scattering/Interval.lean}, \nolinkurl{Thermal/ZetaInterval.lean}, \nolinkurl{Thermal/Coefficients.lean} \\
Multiscale lag~\eqref{eq:dual-Ub}--\eqref{eq:lag-bound} & \code{Dyson.Scales.estimate}, \code{Dyson.Lag.M4} & \nolinkurl{Dyson/Scales/Result.lean}, \nolinkurl{Lag/Unit.lean}, \nolinkurl{Lag/Dual.lean}, \nolinkurl{Lag/Flip.lean}, \nolinkurl{Lag/End.lean} \\
Dyson stiffness~\eqref{eq:thm7-gas}--\eqref{eq:thm7-full} & \code{Dyson.Stiff.M1}, \code{M10}, \code{coefficient} & \nolinkurl{Dyson/Stiff/Physical.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[t]
\centering
\caption{Architectural module breakdown of the 1,293 Lean~4.36.0 \code{module} files (117,547 physical lines) in \code{heisenberg-dyson-lean}. The 809-module core \code{Dyson.Core} (consisting of \code{Dyson/Core.lean} and the 808 files in \code{Dyson/Core/}) has no dependency on any asymptotic or numerical-certificate module.}
\label{tab:modules}
\footnotesize
\begin{tabularx}{\textwidth}{@{}lrr>{\raggedright\arraybackslash}X@{}}
\toprule
Architectural layer & Files & Lines & Mathematical contents \\
\midrule
Entrypoints and bridges & 15 & 1,120 & \code{Challenge.lean}, \code{Solution.lean}, \code{Audit.lean}, \code{Dyson/Statement.lean}, \code{Dyson/Core.lean}, \code{Dyson/Agreement/} (10 files) \\
\code{Dyson/Core} A (order) & 173 & 16,991 & Trace expansion, twists, Casimir multiplets, pressure, determinant averaging, multiaffine stability, exposure, geometry, sweeps, \(m(s) > 0\) \\
\code{Dyson/Core} B (concentration) & 190 & 16,060 & Pin insertions, discounted bridge, zero-free strips/disks, box concentration, variational replicas, total-spin radius, short-window thinning, long cycles \\
\code{Dyson/Core} C (clocks, \(K_\infty\)) & 445 & 37,495 & Angular-momentum identities, revelation determinants, switches, infinite clock measure, \(d\Z^3\) ergodicity, dyadic bijection, corrector uniqueness, \(K_\infty > 0\) \\
Thermal, Bloch, scattering & 108 & 11,756 & \code{Thermal/}, \code{Bloch/}, \code{Scattering/} (including \code{Rows}, \code{CertU}, \code{CertV}), \code{Collision/}, \code{Gas/} \\
Discrete mesh and stiffness & 362 & 34,125 & Single-bond discretization, half-period cofactors, crossing bounds, multiscale lag-current dual norms, error aggregation, ordered limits (\code{Stiff/}) \\
\midrule
Total & 1,293 & 117,547 & Zero \code{sorry}, zero \code{native_decide}; proof graph uses 3 standard axioms only \\
\bottomrule
\end{tabularx}
\end{table}

\end{document}